\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\pdfmapfile{+ps2pk35.map}
\pdfmapfile{+pazo.map}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo}
\usepackage[scaled=.91]{helvet}
\usepackage{tikz}
\usepackage{booktabs,array,microtype,xcolor,fancyhdr}
\usepackage[a4paper,left=28mm,right=28mm,top=26mm,bottom=26mm,headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\definecolor{ink}{HTML}{102D40}
\definecolor{sea}{HTML}{006763}
\definecolor{mut}{HTML}{445F70}
\definecolor{hr}{HTML}{ACBFC5}
\definecolor{pale}{HTML}{EDF5F4}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=false,bookmarksopen=true,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Relational Dynamics and the Emergence of Physical Structure: Main Results and Open Problems},
  pdfauthor={Yangcheng Li},
  pdfsubject={Conditional reconstruction, neutral thresholds, induced curvature and lattice stability},
  pdfkeywords={quantum reconstruction, particle-hole excitations, Clifford relations, induced gravity, inverse spectral theory, lattice models}}
\newcommand{\website}{\href{https://liyc-math.github.io/unification.html}{liyc-math.github.io/unification.html}}
\newcommand{\pg}[3]{\clearpage\phantomsection\hypertarget{p#1}{}\pdfbookmark[0]{#1. #2}{bm#1}
\noindent{\color{sea}\sffamily\bfseries\small \S#1\quad\textbar\quad #3\par}\vspace{4pt}
{\sffamily\bfseries\fontsize{18.5}{21.5}\selectfont\raggedright #2\par}\vspace{6pt}}
\newcommand{\lead}[1]{\par\noindent{\color{sea}\bfseries #1.}\enspace}
\newcommand{\stmt}[2]{\par\addvspace{6pt}\noindent{\sffamily\bfseries\color{sea}#1}\enspace{\bfseries #2.}\enspace\ignorespaces}
\newcommand{\sub}[1]{\par\addvspace{7pt}{\sffamily\bfseries\fontsize{12}{14}\selectfont #1\par}}
\newcommand{\note}[2]{\par\addvspace{7pt}\noindent\begingroup\setlength{\fboxsep}{9pt}%
  \colorbox{pale}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\small\color{ink}%
  {\bfseries\color{sea}#1}\enspace #2\end{minipage}}\par\endgroup}
\newcommand{\qed}{\unskip\nobreak\hfill\mbox{\color{sea}$\square$}}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\ZZ}{\mathbb Z}
\DeclareMathOperator{\tr}{tr}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon~#1}}
\newcommand{\zen}[1]{\href{https://zenodo.org/records/#1}{Zenodo~#1}}
\newcommand{\lit}[1]{\hyperlink{ref#1}{\textup{[#1]}}}
\newcommand{\refitem}[2]{\par\addvspace{5pt}\noindent\hangindent=25pt\hangafter=1\hypertarget{ref#1}{}{\makebox[25pt][l]{\color{sea}\sffamily\bfseries #1}}#2\par}
\begin{document}
\color{ink}
\fontsize{11.3}{13.6}\selectfont
\setlength{\abovedisplayskip}{7pt plus 1pt minus 3pt}\setlength{\belowdisplayskip}{7pt plus 1pt minus 3pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{5pt}


\phantomsection\hypertarget{p1}{}\pdfbookmark[0]{Title and abstract}{title}
{\sffamily\bfseries\fontsize{26}{29}\selectfont\raggedright
Relational Dynamics and the\\
Emergence of Physical Structure\par}
\vspace{6pt}
{\sffamily\fontsize{17}{20}\selectfont\color{sea}Main Results and Open Problems\par}
\vspace{10pt}
{\large\bfseries Yangcheng Li\par}
{\sffamily\small School of Mathematical Sciences, South China Normal University, China\\
\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\quad\textbar\quad\website\par}
\vspace{10pt}{\color{hr}\hrule height .55pt}
\vspace{10pt}

\sub{Abstract}
Which aspects of a physical theory are fixed by the outcomes of measurements? We study this question for joint states, free propagation, curvature response and a fixed lattice vacuum. In a finite convex model, access to boundary zeros makes three families of probability comparisons sufficient to detect any direction hidden from product measurements.

For a finite Hermitian symbol affine in momentum, we compare the fastest packet velocity with the minimum energy of a neutral particle--hole pair. An absolute threshold bound along a basis and its negatives determines the entire neutral edge and a common Clifford form. Persistence of a full crossing under arbitrary traceless controls, together with a reducing-block condition, then forces two crossing levels and three translation directions.

For minimally coupled scalars, Dirac fields and massive vectors with a massless Dirac sector, finiteness of two vacuum coefficients fixes a positive curvature response when there are at most two positive mass levels. Adding a third positive level permits a negative response. A finite-temperature identity relates the curvature coefficient to a difference of gauge responses. We prove that exact agreement on all subintervals of any open temperature window determines the signed curvature weight, while leaving some field multiplicities undetermined.

In a local Hamiltonian model, changing the transition rates between geometric configurations preserves the calibrated response and changes the motion. In a separate interacting lattice model, long-wave shear excludes two proposed couplings to strain. We give further tests at fixed coupling. A common microscopic realization, one physical evolution accounting for these readings and an independent observational test remain open.

{\small\textbf{Keywords}\quad Quantum reconstruction, particle--hole threshold, induced gravity, inverse spectral theory, lattice stability.\par}

\note{Scope.}{This preprint develops twenty results from the author's monograph \lit{1}. The \hyperlink{p3}{guide on page 3} distinguishes proofs given here from deductions that use stated external inputs. The numerical example is a model calculation.}

\pg{2}{What can measurements determine?}{Introduction}
One experiment counts returns of a tag transported along a random path. Another measures how the energy of free fields changes when a spatial metric is deformed. Both can assign the same relative weight to curvature and gauge response. Does agreement determine how the metric moves? Equation \hyperlink{p23}{(23.1)} gives a direct reason it need not. A transition rate cancels from the calibrated response but still controls motion.

We approach this question by seeking changes that preserve every observation in a given experiment. For a joint state the change can be a displacement invisible to product tests. For a free excitation it can be an energy offset invisible to a velocity measurement. For a geometric response it can be a change in a transition rate that cancels under calibration. Which changes survive depends on the experiment.

\sub{Contributions and relation to prior work}
\lead{Joint measurements and free motion} Predictive states \lit{2} and operational reconstructions of quantum theory \lit{3}, \lit{4}, \lit{5} motivate the distinction between separating states and implementing physical operations. \hyperlink{p5}{Theorem 5.1} gives a zero-probability criterion for the former. For propagation we take calibrated operations as input. \hyperlink{p9}{Theorem 9.1} starts from an affine symbol and compares two observables. Related approaches use energy positivity in all frames \lit{10} or isotropy in three dimensions \lit{11}. \hyperlink{p12}{Theorem 12.1} adds a separate perturbation test.

\lead{Static response} Known constituent sum rules \lit{14}, \lit{15} leave a sign question. \hyperlink{p17}{Theorem 17.1} classifies the three-level case, and \hyperlink{p17}{Counterexample 17.2} locates its failure. \hyperlink{p18}{Proposition 18.1} asks when an independently prescribed path experiment gives the same ratio. \hyperlink{p19}{Theorem 19.1} and \hyperlink{p20}{Theorem 20.1} give a thermal test and a converse. The continuation argument in \S20 reduces the required temperature domain to any open window.

\lead{Geometry and stability} The geometric results in \hyperlink{p24}{\S\S24--27} assume a smooth or canonical metric. They isolate the additional measurements or bracket identities needed to obtain a field equation. \hyperlink{p28}{Sections 28--32} instead fix a particular many-body Hamiltonian. Under the crossing and gap assumptions in \S32, matching the target's 240 charged levels at fixed coupling forces at least 241 levels in a specified window at a coupling chosen separately for each volume.

\note{Logical dependence.}{The propagation argument does not require the spectral count of \S17. The thermal argument uses the free fields of \S16 and can be read independently of quantum reconstruction. Neither sector supplies the interacting ground state of \S28. \hyperlink{p33}{Section 33} gives tests of these missing connections.}

\lead{How to cite this paper} Y. Li, \emph{Relational Dynamics and the Emergence of Physical Structure: Main Results and Open Problems}, preprint, 24 December 2026. A statement number such as Theorem 19.1 identifies a result within this paper.

\pg{3}{Results, proof status and source locations}{Guide to the paper}
The first column links to this paper. The final two columns identify the source statement and printed page in the w001 research text \lit{1}. A \emph{proof} establishes the displayed result under its stated assumptions. A \emph{reduction} uses an identified input or proves a restricted implication of the source result. A \emph{construction} specifies preparations and checks their consequences.

\vspace{6pt}
\begingroup
\small
\renewcommand{\arraystretch}{1.31}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llllr@{}}
\toprule
\textbf{Here} & \textbf{Question or conclusion} & \textbf{Treatment} & \textbf{w001} & \textbf{Page}\\
\midrule
\hyperlink{p4}{\S4} & Minimal predictor including failures & Proof & AZ.3.1 & 9494\\
\hyperlink{p5}{\S5} & Product separation by zero events & Proof & BD.8.2 & 9555\\
\hyperlink{p6}{\S\S6--7} & Counts, rotations and complex operations & Reduction & BD.9.2 & 9556\\
\hyperlink{p8}{\S8} & Occupations and exterior powers & Proof & 1561.1 & 5811\\
\hyperlink{p9}{\S\S9--11} & Neutral edge and the common cone & Proof & 1565.1 & 5818\\
\hyperlink{p12}{\S12} & Crossing and translation dimension & Proof & 1567.1 & 5823\\
\hyperlink{p13}{\S13} & Free fields from calibrated registers & Reduction & 1575.1 & 5847\\
\midrule
\hyperlink{p14}{\S\S14--15} & Mass scale and curvature from paths & Reduction & 1205.3 & 4543\\
\hyperlink{p16}{\S\S16--17} & Sign theorem and four-level counterexample & Proof & 1583.1 & 5870\\
\hyperlink{p18}{\S18} & Matching two response ratios & Proof & 1585.2 & 5874\\
\hyperlink{p19}{\S\S19--21} & Thermal identity and inverse theorem & Proof & 1589.1 & 5882\\
\hyperlink{p22}{\S\S22--23} & Local generator and three preparations & Construction & 1590.1 & 5884\\
\midrule
\hyperlink{p24}{\S24} & Curvature tests in a known geometry & Reduction & 132.5 & 872\\
\hyperlink{p25}{\S25} & Kinetic rigidity after bracket comparison & Reduction & 366.1 & 2023\\
\hyperlink{p26}{\S26} & Stream energy from a weak bracket & Reduction & AQ.1.1 & 8973\\
\hyperlink{p27}{\S27} & Infinite response rank for separated masks & Reduction & 1509.1 & 5620\\
\midrule
\hyperlink{p28}{\S\S28--29} & Long-wave shear instability & Proof & BI.3.1 & 9744\\
\hyperlink{p30}{\S30} & One response law across box sizes & Reduction & BK.8.1 & 9856\\
\hyperlink{p31}{\S31} & A summability obstruction & Proof & BL.2.1 & 9859\\
\hyperlink{p32}{\S32} & Extra charged level at a moving coupling & Proof & BL.4.1 & 9864\\
\bottomrule
\end{tabular*}\par
\endgroup

\sub{Conventions}
Numbered statements and equations are local to this paper. A citation such as \lit{1}, 1565.1 refers to the monograph. Symbols are defined within each argument. In particular the band count in \S9 and probe rank in \S15 are independent. In \S\S16--23 a mass level means a distinct value of squared mass, including zero. In \S\S28--32 the parameter $m$ is a lattice penalty. Natural units are used throughout.


\pg{4}{What does an experimental record determine?}{Prediction / AZ.3.1}
Two detectors can have the same last reading and different probabilities for the next click. The appropriate test of equivalence compares every possible continuation. We use the predictive-state construction of \lit{2} to specify what a reconstruction must preserve, including the rate of unsuccessful attempts.

A letter $a=(x,j)$ records a setting and its outcome, including failure. Write the earliest letter on the right. Let $p(h)$ be the probability of a finite word given its settings, with $p(\varnothing)=1$ and $\sum_j p((x,j)h)=p(h)$. Work at a single repeatable type with all concatenations allowed. Define
\[
 v_h(w)=p(wh),\qquad V=\operatorname{span}_{\RR}\{v_h\},\qquad u(v)=v(\varnothing).
\]
\stmt{Proposition 4.1}{Minimal linear prediction} If the history--future matrix $(p(wh))_{w,h}$ has finite rank $r$, there is an exact $r$-dimensional linear realization, unique up to change of basis among minimal realizations.

\lead{Proof} Set $(L_a v)(w)=v(wa)$. Relations among the columns hold on the shifted rows too, so $L_a v_h=v_{ah}$ is well defined. These maps preserve the cone generated by the columns and $\sum_j uL_{(x,j)}=u$. Every entry of $v_h$ lies between zero and $p(h)$ by successive summation. Thus $p(h)=0$ gives the zero column. For a positive history the state and its update are
\[
 s_h=v_h/p(h),\qquad s_{ah}=L_a s_h/(uL_a s_h)\quad\text{if }uL_a s_h>0.
 \tag{4.1}
\]
Any exact linear realization sends its reachable vectors to their columns by evaluation on future rows. This map intertwines the shifts and surjects onto $V$. At dimension $r$ it must be an isomorphism.\qed

\lead{An independent check} Choose an invertible minor $B_{ij}=p(w_i h_j)$ of size $r$. Set $B_{a,ij}=p(w_i a h_j)$ and $x(h)_i=p(w_i h)$. Expanding $v_h$ in the chosen columns gives the prediction $x(ah)=B_a B^{-1}x(h)$ on unused histories. This requires a global rank bound. A counter that changes output only after $D$ trials agrees with a constant device through trial $D$.

\lead{Sensitivity to the chosen minor} Write $A_a=B_a B^{-1}$ and $\widehat A_a=(B_a+\Delta_a)(B+\Delta)^{-1}$. If $\|\Delta\|<\sigma_{\min}(B)$ in spectral norm, then
\[
 \|\widehat A_a-A_a\|\le
 \frac{\|\Delta_a\|+\|A_a\|\,\|\Delta\|}{\sigma_{\min}(B)-\|\Delta\|}.
\]
Indeed $(\widehat A_a-A_a)(B+\Delta)=\Delta_a-A_a\Delta$. A nearly singular minor can therefore defeat a finite-precision test even at the correct rank.

\note{Why keep failures?}{Two postselected devices may send every input to the same normalized state, one succeeding with probability $1/2$ and the other with $1/4$. Equation (4.1) preserves the distinction through $uL_a s_h$.}

\pg{5}{When do product tests identify a joint state?}{Joint states / BD.8.2}
Let $K$ be a compact convex base spanning a finite-dimensional real space, with normalization $u=1$ on $K$. A linear map $\pi$ records all product probabilities including normalization, so $N=\ker\pi\subset\ker u$. Suppose $\pi i=I$ for a linear section $i$ sending mixtures of independent tables into $K$. Choose a table $c$ interior to those mixtures in the normalized table hyperplane. Put $z=ic$ and $F=K\cap\pi^{-1}(c)$.

Take reversible linear automorphisms $h_1,k$ of $K$ preserving $N,F$ and fixing $z$. Set $h_2=kh_1k^{-1}$ and $h_3=h_1h_2$. Physically $h_1,h_2$ implement conjugate local half turns. We leave their action on $N$ unspecified. At every point of $F$ on the relative boundary of $K$, require an accessible nonzero linear effect $0\le e\le u$ vanishing there.

\stmt{Theorem 5.1}{Zero probabilities and product separation} $N=0$ if and only if every $y\in F$ and every accessible effect pass
\[
 \begin{aligned}
 e(h_1y)=0&\implies e(h_1^{-1}y)=0,\\
 e(y)=e(hy)=0&\implies e(z)=0\quad(h=h_1,h_3).
 \end{aligned}\tag{5.1}
\]
\lead{Proof} For interior $x_0\in K$, the table $c'=c+\delta(c-\pi x_0)$ is an allowed mixture for small $\delta>0$. Thus $(\delta x_0+ic')/(1+\delta)$ is interior over $c$. Averaging its iterates under any one turn yields an interior fixed point $x$ in $F$. Indeed every iterate carries the same small ball with it in the norm with unit ball $K-K$ on $\ker u$. The averages retain that ball and any limit point is fixed by telescoping.

Put $A=h_1^{-2}$. Substitution of $h_1^{-1}y$ propagates a zero at $y$ to $Ay$. If $(I-A)v\ne0$ for $v\in N$, extend $x+t(I-A)v$ to its boundary point $y$, using $x$ fixed by $h_1$. An effect vanishing there vanishes on the averages $x+t(v-A^mv)/m\to x$, impossible for a nonzero positive effect.

Neither $h_1$ nor $h_3$ can fix a nonzero $v\in N$. Otherwise perturb its fixed interior $x$ along $v$ to ensure $x\ne z$. At the fixed boundary point $y=x+t(x-z)$ a vanishing effect gives $e(z)=(1+t)e(x)/t>0$, violating (5.1). Thus $h_1$ is an involution on $N$ without fixed vectors, hence $-I$. Conjugacy gives $h_2=-I$ there. Then $h_3$ fixes $N$, forcing $N=0$. Conversely $F=\{z\}$ when $N=0$.\qed

\lead{Physical scope} The boundary and interior here are relative to $u=1$. For the full dual order interval boundary access follows by rescaling a supporting affine functional to have minimum zero and maximum one. A physical apparatus needs an actual implementation of such an effect and access to the corresponding preparations.

\note{Separation is weaker than boundary access.}{Append a hidden coordinate $v\in[-1,1]$ to an ordinary base. Erase it under $\pi$, set it to zero under $i$ and leave it fixed under turns. At an interior central table all nonzero ordinary effects are positive. Add the readout $1/2\pm v/4$. These effects distinguish different tags but cannot vanish. The tests (5.1) pass despite the hidden coordinate.}

\pg{6}{What can three repeated counts reveal?}{Reconstruction / BD.9.2}
The previous theorem tests a joint state. On one system a different question arises. Can repeated readings certify an event that is excluded exactly for a positive fraction of preparations? The following part of BD.4.1 requires a reflection symmetry, stated as an inner product condition on records.

In finite dimension use a closed generating cone $C$ with compact base $u=1$, an interior normalized $o$ and an inner product $[\, ,\, ]$ nonnegative on $C\times C$, with $[o,x]=u(x)$. A finite family of positive branches has $T=\sum_a L_a$, $uT=u$. Reversal permutes the family with $L_{\bar a}=L_a^*$. Suppose for every $a$,
\[
 uL_a TL_{\bar a}o\ge uL_a L_{\bar a}o.
\]
\stmt{Lemma 6.1}{The contact count is a mixture} For each contact $a$, $m_j=uL_a^j o$ has the form $\sum_i\mu_i p_i^j$, where $\mu_i>0$, $\sum_i\mu_i=1$ and $p_i\in[0,1]$.

\lead{Proof} The self-adjoint $T$ fixes $o$ and is power bounded since it preserves the compact base. Hence $I-T\ge0$. The comparison gives $[v,(I-T)v]\le0$ at $v=L_{\bar a}o$, so all $L_a o$ are fixed. Let $P$ be the positive Ces\`aro projection onto the fixed space. On its cone both $PL_a$ and $I-PL_a$ are positive, by summing the other branches. Every extreme ray is therefore an eigenray. Such rays span, so these operators commute with their adjoints $PL_{\bar a}$ on the fixed space. Each is normal with real eigenvalues and hence self-adjoint.

For one $a$, group the rays by eigenvalue $p_i$ and decompose $o=\sum_i o_i$ into the corresponding positive orthogonal parts. Since $0\le L_a o_i\le To_i=o_i$, nonnegativity of the pairing makes the differences $L_a o_i-p_i o_i$ mutually orthogonal. Their sum vanishes as $L_a o$ is fixed. Each is zero. Take $\mu_i=[o_i,o_i]$ for the nonzero parts.\qed

The observable combination of the first three counts is
\[
 \Delta=m_1m_3-m_2^2=\sum_{i<j}\mu_i\mu_j p_i p_j(p_i-p_j)^2.
 \tag{6.1}
\]
Requiring the left side to be nonpositive at every nonzero contact forces one positive value per contact. At a contact with $m_2>m_1^2$, the excluded weight $1-m_1^2/m_2$ is positive.

\lead{An example} If half the weight has contact probability $0$ and the remainder probability $1/2$, the counts are $1/4,1/8,1/16$ and the excluded weight is $1/2$. A mixture with two distinct strictly positive probabilities would make the displayed sum strictly positive. A small positive $\Delta$ by itself cannot certify an exact exclusion. In fact for $m_1>0$ the weights $\lambda_i=\mu_i p_i/m_1$ describe the population conditioned on success. Its variance in $p_i$ is precisely $\Delta/m_1^2$. Thus an approximate equality controls dispersion among successes and has poor sensitivity to a population whose contact probability approaches zero.

\pg{7}{From a local contrast to quantum operations}{Composition and control / BD.9.2 and 1538.1}
The contrast of \S6 leaves two questions open. What fixes the shape of the state space? Which operations can an experiment implement exactly?

\lead{Local geometry} As in \lit{1}, AZ.6--9 and BD.9.2, take reversible paths from the identity with rank-two velocities whose images contain a contrast $e\ne0$ common to all. Use the centroid as origin and average an inner product over the compact group closure. Each velocity $D$ is skew and rotates the plane of $e,De$. If the $De$ span $e^\perp$, linear combinations give all rotation generators involving $e$. Brackets give the other planes. Invariance and convexity force a ball. A nontrivial continuous rotation fixing $e$ requires $l\ge3$ dimensions.

\lead{Why three dimensions} Assume sharp product tests, pair separation by Theorem 5.1, product spanning on all powers and the generator restriction of \lit{1}. After local subtraction a nonzero interaction lies in $(\bigwedge^2\RR^l\otimes\RR^l)\oplus(\RR^l\otimes\bigwedge^2\RR^l)$ and cannot occupy one summand alone. Under local signs with $\prod_i\epsilon_i=1$, a plane has character $\epsilon_i\epsilon_j$ for $i\ne j$ and a vector has character $\epsilon_k$. Averaging local conjugations against a character isolates a forbidden summand unless the two families overlap. Equality requires complementary index sets, so $l=3$.

Assume the Pauli generator identification of \lit{1}. Symmetric pair signs with $s_{ij}s_{jk}s_{ki}=1$ disappear on choosing site signs $s_{1i}$ relative to site 1. A commutator with a two-site Pauli term that anticommutes at one occupied site extends a string to a new site. Local rotations vary each factor. This generates all traceless directions. In the group closure a rank-one product projector reaches every pure state. Convexity includes all density matrices and rotated product tests exclude negative eigenvalues. Compare \lit{3}--\lit{5}.

\lead{Exact control} For the classification in \lit{1}, Theorem 1538.1, use the finite causal setting of \lit{6}, \S1.1. All normalized states, including composite states, are preparable. Suppose product tests separate states on every pair. Write $W_X=\ker u_X$ and let $\mathcal S_X$ consist of actual channels $T$ on $X$ with $|\det(T|_{W_X})|=1$. Assume each type is a factor of some $X$ with a finite list in $\mathcal S_X$ acting irreducibly over $\RR$ on $W_X$. On one type require a nonsingleton compact connected subset of $\mathcal S_X$. Theorem 2 of \lit{6} then gives every finite quantum instrument. The connected set promotes density to exact unitary control. A unitary dilation with readable flags implements all branches jointly at the prescribed probabilities.

In \lit{1} the nonnegative initial slopes of all mean squared joint scores force the contact to preserve the product span and its volume. Circuit preparations must span the full space at unbounded widths. Padding and discarding extend product spanning to all factors, giving local tomography. The returned controls and contact act irreducibly on differences. Taking a basis of their linear span from the actual motions gives a finite list. A nonzero marginal slope yields a nonconstant contact arc. Theorem 1 of \lit{7} also applies. Use its contrast test (4) and take $y$ in (5) to be the returned setting $\eta$ minus the blank $\omega$.

\lead{Input to \S13} We assume calibrated finite complex registers, preparations, projective readouts and unitary waits with spectators. Control alone does not fix the Hamiltonian.


\pg{8}{When is a register a free fermion system?}{Occupations / 1561.1}
Take $s\ge2$ commuting projections $n_j$ with exactly one joint ray for each binary word. A Hamiltonian $H$ preserves $N=\sum_j n_j$, with vacuum energy zero. Let $h$ be its one-particle restriction in the occupation basis. Require the graph with edges $ij$ whenever $h_{ij}\ne0$, $i\ne j$, to be connected. For any $\tau>0$ form
\[
 \mathfrak l=\operatorname{Lie}_{\RR}\{\,\mathrm i e^{\mathrm{i}tH}n_j e^{-\mathrm{i}tH}:1\le j\le s,\ 0<t<\tau\,\}.
\]
\stmt{Theorem 8.1}{A converse from the response rank} $\dim_{\RR}\mathfrak l\ge s^2$. Equality holds exactly when one rephasing of the occupation rays identifies the $k$-particle sector with $\bigwedge^k\CC^s$ and gives
\[
 H=\dd\Gamma(h)+f(N),\qquad f(0)=f(1)=0,
 \tag{8.1}
\]
where $\dd\Gamma(h)$ sums $h$ over the exterior factors.

\lead{Proof} Analyticity extends the generating span to all $t\in\RR$. On one particle the complexification contains the diagonal units and their commutators with $h$. The commuting diagonal adjoint actions project onto individual off-diagonal weights, isolating $h_{ij}E_{ij}$ at each edge. Brackets along simple paths give every matrix unit. Thus the real restriction is onto $\mathfrak u(s)$ and at equality an isomorphism.

Lift $E_{ab}$ through its complexified inverse to $X_{ab}$. Then $X_{aa}=n_a$, $X_{ab}^*=X_{ba}$. For $a\ne b$ the diagonal weights permit only the move from occupied $b$ to vacant $a$. On such a word, $[X_{ab},X_{ba}]=n_a-n_b$ forces unit modulus of the move.

Start with the $k$ leftmost slots occupied. Set phases along adjacent right moves to make their entries one. Paths to any word give the same phase. Indeed the first move on one path must occur on the other since particles cannot overtake. Until then the source stays filled and its neighbour empty. Intervening moves are disjoint and commute with it. Move it to the front and induct. These are precisely the adjacent exterior moves. Adjoints and brackets determine the remaining signs.

Conjugation by the wait preserves $\mathfrak l$. By injectivity its derivative agrees with that of $\dd\Gamma(h)$. Their generator difference commutes with the occupations and moves, hence is constant at each $N$. Conversely $f(N)$ drops out of every generator and the exterior image has dimension $s^2$.\qed

\lead{Why the sector energy matters} Free evolution requires one further check on (8.1). For a fixed pair compare the four diagonal energies with neither, either or both slots occupied, keeping the same $k$ spectators. The mixed difference is $f(k+2)-2f(k+1)+f(k)$. If zero for each $0\le k\le s-2$, then $f=0$. For instance $f(N)=gN(N-1)/2$ is invisible to the occupation orbit at every time but gives mixed difference $g$.

Theorem 8.1 infers an exterior representation often assumed in fermionic control \lit{8}. A disconnected graph can require new occupation probes. Changing coordinates on the wait and probes together preserves the missing edges.

\pg{9}{From a propagation front to a neutral edge}{Neutral thresholds / 1565.1}
Occupation tests constrain a finite register. To infer spacetime propagation, one must also specify a translation action, a momentum limit and which energy differences are accessible. The next result compares the fastest packet velocity to the cheapest neutral particle--hole excitation. In a translation-invariant continuum limit take a finite $r\times r$ Hermitian symbol
\[
 H(p)=A(p)+B,\qquad A(p)=\sum_j p_j A_j,\qquad p\in\RR^d,\quad d\ge2.
\]
This affine form and the retained bands are inputs. Let $K$ be the convex hull of the velocities $(z^*A_j z)_j$ for unit $z$. Their directional maximum is $h(n)=\lambda_{\max}A(n)$. Initially localized packets with constant polarization measure the velocities by $\mathrm i[H,x_j]=A_j$. Assume $0\in\operatorname{int}K$.

Fill the negative energies. With $E_a$ the eigenvalue branches, define
\[
 \nu(k)=\operatorname*{ess\,inf}_{q,a,b}\{E_a(q+k)-E_b(q):E_a(q+k)\ge0>E_b(q)\}.
\]
Use Lebesgue measure for $q$, counting measure on the bands and $+\infty$ for an empty list. A physical reading needs spectral weight arbitrarily near the edge. For example, sum over all matrix-unit probes. For any normalized pair of eigenvectors $x,y$, $\sum_{ij}|x^*E_{ij}y|^2=1$. With a positive integrable weight $w(q,k)$ in $q$ the summed response is
\[
 \dd S_k(\omega)=\int w(q,k)
 \sum_{\substack{a\ \text{empty at }q+k\\b\ \text{filled at }q}}
 \delta_{E_a(q+k)-E_b(q)}(\dd\omega)\,\dd^d q.
\]
Distinct final particle--hole pairs are orthogonal, even at equal energies. The measure below a strict threshold is positive exactly when a pair has cost below it on a set of positive measure. A probe missing interspecies transitions can give a higher edge.

\stmt{Theorem 9.1}{Opposite rays determine the full edge} For a basis $n_i$ require the following absolute comparison, with $t$ a momentum scale.
\[
 \liminf_{t\to\infty}\{\nu(tn)-th(n)\}\ge0\quad(n=\pm n_i,\ 1\le i\le d).
 \tag{9.1}
\]
Then there exist $Q=Q^{\mathsf T}>0$, drift $b$ with $b^{\mathsf T} Q^{-1}b<1$ and $m_0\ge0$ such that
\[
 \nu(k)=b\cdot k+\sqrt{k^{\mathsf T} Qk+4m_0^2}\quad\text{for every }k.
 \tag{9.2}
\]
The proof yields the Clifford form (11.1) and the filling constraint (11.2). The edge alone does not fix the higher masses or the band multiplicities. Finitely many directions still require arbitrarily large transfers in the limiting system.

\pg{10}{Why transverse splitting lowers the edge}{Proof of Theorem 9.1 / I}
\lead{Two slopes} Fix one tested $n$ and put $\lambda_+=h(n)>0$ and $\lambda_-=-h(-n)<0$. Near a sufficiently large multiple of $n$ choose a bounded open ball on which each momentum $q$ admits both filled and empty levels. Such a ball exists by continuity and $H(tn)/t\to A(n)$.

At $q+tn$, pair any empty energy with a filled one at $q$. Its value is at least $t\lambda_+-O(1)$. Pair any filled energy with an empty one at $q$ using transfer $-tn$. Its value is at most $t\lambda_-+O(1)$. These bounds apply almost everywhere. To use several comparisons at once, take positive integer $t\to\infty$ and intersect the corresponding translated full-measure sets. Since $H(q+tn)/t\to A(n)$ uniformly on this ball, no third slope is possible.

\lead{Scalar compressions} Write $P_\pm$ for the two spectral projections. At $s\pm tn/2$ follow the clusters from the same $P=P_+$. Their energy lists, including multiplicities, are
\[
 \pm t\lambda_+/2+\operatorname{spec}(PH(s)P|_{\operatorname{ran}P})+O_s(t^{-1}).
 \tag{10.1}
\]
Indeed choose a skew-adjoint off-diagonal $X_\pm$ satisfying $[X_\pm,\pm A(n)/2]=-H(s)_{\mathrm{off}}$ by dividing between the two distinct slopes. Conjugating by $\exp(X_\pm/t)$ leaves the block diagonal part up to operator norm $O(t^{-1})$ locally uniformly in $s$. Min--max gives (10.1).

The first cluster is empty and the second filled. Pairing the lowest empty member with the highest filled member costs $th(n)$ minus the spectral diameter of the compression, up to $O_s(t^{-1})$. A positive diameter at even one $s$ gives a fixed deficit on a neighbourhood of positive measure, violating (9.1). The opposite ray treats $P_-$. Setting $s=0$ then subtracting proves that each compression of $B$ and of every $A(s)$ is scalar. Freedom in the internal momentum $s$ is essential.

\lead{If only slopes are known} With $\liminf\nu(tn)/t\ge h(n)$ the two-slope argument still applies. Use offsets $t\rho s$ and divide by $t$. At fixed small $\rho>0$ the matrices tend to $\pm A(n)/2+\rho A(s)$. The same block calculation, now to first order in $\rho$, gives
\[
 \limsup_{t\to\infty}\nu(tn)/t\le h(n)-\rho\operatorname{diam}\operatorname{spec}(PA(s)P|_{\operatorname{ran}P})+O_s(\rho^2).
\]
Letting $\rho\downarrow0$ forces scalar compressions of $A(s)$ alone.

\lead{A bound at finite transfer} For the top projection $P=P_+(n)$ put $g=h(n)+h(-n)$, $D=\|H(s)\|$. For $t\min(h(n),h(-n))>4D$, the same comparison gives
\[
 \operatorname{diam}\operatorname{spec}(PH(s)P|_{\operatorname{ran}P})\le th(n)-\nu(tn)+8D^2/(tg).
 \tag{10.2}
\]
In the upper cluster, eliminate the other block by a Schur complement. Its correction to the upper block is positive and has norm at most $D^2/(tg/2-2D)\le4D^2/(tg)$ for energies at or above the lowest compressed upper eigenvalue. Adding that bound to the latter yields a nonpositive direction of the shifted complement. Inertia then bounds the lowest upper level from above. Apply the same argument to $-H(s-tn/2)$ and add the two errors. This controls a specified offset, without any uniform expansion over all offsets.

\pg{11}{The common quadratic form and its filling}{Proof of Theorem 9.1 / II}
\lead{Principal part} Define $b\cdot n_i=(h(n_i)-h(-n_i))/2$, $r_i=(h(n_i)+h(-n_i))/2$, $C(p)=A(p)-(b\cdot p)I$ and $D_i=C(n_i)/r_i$. Each $D_i$ squares to $I$. In the $D_i$ splitting the diagonal blocks of $D_j$ are scalar by \S10. The off-diagonal blocks cancel in the anticommutator. By symmetry,
\[
 \{D_i,D_j\}\in\operatorname{span}(I,D_i)\cap\operatorname{span}(I,D_j).
\]
For $i\ne j$ this intersection consists of scalars. Indeed a nonzero $p$ with scalar $A(p)$ would place $K$ in a hyperplane. Thus $\{C(p),C(q)\}=2p^{\mathsf T} QqI$, where $p^{\mathsf T} Qp=\tr C(p)^2/r>0$ for $p\ne0$. For $p\ne0$, choose nonzero $q\perp_Q p$. Then $C(q)$ is invertible and interchanges signs. Both multiplicities are equal, $h(p)=b\cdot p+\sqrt{p^{\mathsf T} Qp}$ and positivity of $h$ off zero gives $b^{\mathsf T} Q^{-1}b<1$. This part needs only the slope test.

\lead{Constant term} Let $e=\tr B/r$. The scalar diagonal blocks of $B-eI$ relative to $D_i$ are opposite by equal multiplicities. Thus $\{C(p),B-eI\}=2p^{\mathsf T} Qk_0 I$ for a unique $k_0$. Put $M=B-eI-C(k_0)$, $x=p+k_0$ and $\mu=e-b\cdot k_0$. Then
\[
 H(p)=(\mu+b\cdot x)I+C(x)+M,\qquad \{C(p),M\}=0.
 \tag{11.1}
\]
Every $M^2=m^2 I$ block is invariant. A perpendicular $C(q)$ also anticommutes with $C(x)+M$, so the energies are $\mu+b\cdot x\pm\sqrt{x^{\mathsf T} Qx+m^2}$.

\lead{Filling} Compare a filled $E$ at $p$ with upper levels at $p\pm tn_i$. Subtract $th(\pm n_i)$ in (9.1) and expand the square root. For almost every $p$,
\[
 E\le\mu+b\cdot x-|n_i^{\mathsf T} Qx|/r_i.
\]
The reverse comparison with distant lower levels gives the lower bound with a plus sign for empty $E$. Hence precisely the lower sheets are filled up to null sets. Let $m_0^2=\min\operatorname{spec}M^2$ and $c=\sqrt{b^{\mathsf T} Q^{-1}b}$. At fixed $\rho=\sqrt{x^{\mathsf T} Qx}$ the extremal values of $b\cdot x$ are $\pm c\rho$. Continuity extends the weak signs from almost all momenta to all. Thus
\[
 |\mu|\le\min_{\rho\ge0}\big(\sqrt{\rho^2+m_0^2}-c\rho\big)=m_0\sqrt{1-c^2}.
 \tag{11.2}
\]
Conversely this bound suffices. Equality in (11.2) can produce a zero mode only at isolated momenta, since $c<1$. After drift subtraction, pair costs are at least the sum of lengths of $(Q^{1/2}(x+k),m_0)$ and $(-Q^{1/2}x,m_0)$. The triangle bound is approached at $x=-k/2$ on minimal sheets, proving (9.2).\qed

\note{An observable consequence.}{All blocks have the same characteristic cone $(\dd y-b\,\dd t)^{\mathsf T} Q^{-1}(\dd y-b\,\dd t)\le\dd t^2$ in the original spatial coordinates. The neutral edge probes only the smallest mass. A larger mass may be invisible to this measurement even though its mode propagates with the same limiting speed.}

\pg{12}{What selects three translation directions?}{Dimension / 1567.1}
A two-level crossing has three real traceless coordinates. This familiar codimension count \lit{9} alone leaves open whether there are additional translation directions. Here $d$ counts independent continuous momentum coordinates. For a lattice with commuting transitive cell displacements, use the free rank of the displacement group modulo the stabilizer. The dimension of a local state ball in \S7 plays no role in this count.

\stmt{Theorem 12.1}{Persistent crossing in the same symbol} Use the velocity and band hypotheses of \S9 and the slope test of \S10 on a basis and its negatives. The bound $d\ge2$ can be dropped here. Assume an isolated coincidence of $m\ge2$ levels in a separated cluster or a symmetry block preserved by controls. Require the following local data.

\lead{Persistence} In a smooth cluster frame let $F(q,a)$ be the traceless part of the $m\times m$ Hamiltonian, $q\in\RR^d$ and $a\in\RR^{m^2-1}$. At the crossing $F(0,0)=0$, and $\partial_a F(0,0)$ is an isomorphism onto the traceless Hermitian matrices. Inside one implicit-function chart require the set of controls preserving a full coincidence somewhere in the chart to have positive Lebesgue measure in every sufficiently small control ball about zero.

\lead{Compatibility} The momentum derivative of the full cluster matrix at the crossing is a reducing block of $A(p)$ in the same translation coordinates. Thus the block and its orthogonal complement are invariant under all $A_j$.

Then $m=2$ and $d=3$.

\lead{Proof} In this chart coincidences obey $a=G(q)$ by the implicit function theorem. If $d<m^2-1$, each compact subpatch has null image. Indeed a bounded derivative sends cubes of side $\delta$ into balls of radius $O(\delta)$, with $O(\delta^{-d})$ cubes. A countable exhaustion contradicts persistence. Hence $d\ge m^2-1\ge3$, justifying the dimension assumption of \S9.

On the reducing block, $C(p)^2=(p^{\mathsf T} Qp)I$. A perpendicular matrix still exchanges signs inside the block. Thus the traceless derivative $p\mapsto C(p)|_{\mathrm{block}}$ is an injection into a real space of dimension $m^2-1$. Equality follows and the map is onto. For $m\ge3$, $\operatorname{diag}(1,-1,0,\ldots,0)$ has nonscalar square, impossible.\qed

\lead{A sharp example} Take $H(q,a)=(q+a)\cdot\boldsymbol{\sigma}$ in three dimensions with the three Pauli matrices. The two levels are $\pm|q+a|$. Every small $a$ moves the coincidence to $q=-a$. Here $K$ is the unit ball, $\nu(k)=|k|$ and the full matrix is the reducing block. The crossing is a property of the family and must be checked under perturbations.

\note{Two limitations.}{Restricted controls can defeat the lower bound. A compression to an arbitrary subspace can defeat the upper bound since $PC^2P-(PCP)^2=PC(I-P)CP$ for an orthogonal projection $P$.}

\pg{13}{What follows for free fields?}{Free motion / 1575.1}
\lead{The accuracy needed} In three dimensions take the direct sum of $\boldsymbol{\sigma}\cdot p+aI$ and $\boldsymbol{\sigma}\cdot p-aI$, where $a>0$ and $\sigma_j$ are Pauli matrices. Each absolute energy is at least $|p|-a$. For $|k|>2a$, a particle in the second block and a hole in the first attain the lower edge $|k|-2a$ at opposite half momenta. All relative slopes pass, but (9.1) fails. A common change of phase cannot remove both offsets.

\sub{Which inferences can be combined?}
Use one calibration of registers, waits, origins of energy, translations and sources throughout. Impose the operational assumption of \S7, equality and the mixed-energy check of \S8, and consistent exterior identifications on overlapping regions. In the continuum limit require convergence of all light blocks to the affine model, convergence of the filled correlations and access to the full neutral edge. These are additional inputs in \lit{1}, 1562.1, 1566.1 and 1570--1571. Convergence of a finite list of probabilities alone cannot control an infimum over all momenta.

Under Theorems 9.1 and 12.1 choose $p'=Q^{1/2}(p+k_0)$, a comoving frame to remove drift, and a common charge phase to remove $\mu$. The remaining free symbol obeys
\[
 h_0=\boldsymbol{\alpha}\cdot p'+M,\qquad h_0^2=|p'|^2I+M^2,\qquad \|\boldsymbol{\alpha}\cdot n\|=1\quad (|n|=1).
\]
On exterior space, creation is wedge multiplication and annihilation its adjoint. The canonical anticommutation relations follow by insertion and deletion of basis factors. Let $P_\pm$ be the spectral projections of $h_0$ onto positive and negative energies. There is no square-integrable zero mode. On Fock space over the positive subspace and the conjugate negative subspace, set
\[
 c(f)=a(P_+ f)+a^*(\overline{P_- f}).
\]
Here $a$ annihilates an excitation. The vacuum occupancy is $\|P_- f\|^2$ in a normalized mode $f$ by the anticommutation relations. The two summands implement the filling of \S11. Particles and holes both have nonnegative energy and all sums of their four-momenta lie in the closed future cone.

For a free solution the density $\psi^*\psi$ and current $\psi^*\boldsymbol{\alpha}\psi$ satisfy the continuity equation. The normal current is bounded by the density. Integrating outside a sphere expanding at unit speed shows that initially vanishing exterior data stay zero there. The unequal-time field anticommutator propagates by this same kernel. At spacelike separation it vanishes, and exchanging even products gives no minus sign. Thus even local observables commute.

The input differs from all-frame positivity and microcausality \lit{10} or isotropic three-dimensional automata \lit{11}. Here the neutral comparisons fix the free cone. Neither an interacting vacuum nor the dynamics of a metric follows from this argument.

\lead{A falsification test} Slow one species to $0<c<1$ at fixed rest mass $m$. Its pair cost $\sqrt{c^2|k|^2+4m^2}$ falls below a second species' unit front at large $|k|$.


\pg{14}{How a stopping time sets a mass scale}{Open paths / 1205.3}
We now change the experiment. A tag follows a random walk until it is lost. From its open trajectory we infer a quadratic cost. From returns of fresh tags we infer a geometric response. No particle statistics or propagation theorem from the preceding sections enters this argument.

\sub{A finite model}
On a finite graph give each site mass $\mu_x>0$, each edge symmetric conductance $c_{xy}>0$, and each orientation a transport $U_{xy}\in U(r)$ from $y$ to $x$, with $U_{yx}=U_{xy}^*$. Jump from $x$ to $y$ at rate $c_{xy}/\mu_x$. Write $P_{0s}$ for the product transporting a tag back to its starting point. On site functions use the real part of the complex inner product weighted by $\mu$. Put
\[
 (L_U f)_x=\mu_x^{-1}\sum_y c_{xy}(f_x-U_{xy} f_y),\quad Q=L_U+uI,\quad u>0.
\]
In this metric $(f,L_U f)_\mu=\sum_{\{x,y\}}c_{xy}|f_x-U_{xy} f_y|^2$. Conditioning on the first jump gives $\mathbb E_x[P_{0s} f(X_s)]=(e^{-sL_U} f)_x$ by the finite backward equation.

\stmt{Proposition 14.1}{Stopped covariance} Start at stationarity $\mu/M$, $M=\sum_x\mu_x$. Use an independent exponential lifetime $T$ of rate $u$ and a centred independent tag $\xi$ with identity covariance in real coordinates. Then
\[
 Y(f)=\sqrt{Mu/2}\int_0^T\langle\xi,P_{0s} f(X_s)\rangle_{\RR}\,\dd s,\qquad
 \mathbb E[Y(f)Y(g)]=(f,Q^{-1}g)_\mu .
 \tag{14.1}
\]
\lead{Proof} On the time triangle $s<s+v$, averaging the two factors over $\xi$ cancels the shared transport. Stationarity at $s$ and survival to $s+v$ give
\[
 \frac{u}{2}\int_0^\infty e^{-us}\,\dd s\int_0^\infty (f,e^{-vQ}g)_\mu\,\dd v=\tfrac12(f,Q^{-1}g)_\mu .
\]
Self-adjointness gives the other half. The second moment of $T$ controls the exchange of integrals.\qed

In a real mass-orthonormal basis, independent sums divided by the square root of their count converge to a Gaussian of precision $Q$. For the mean of $N$ independent copies of that limiting field, the negative log density relative to zero, divided by $N$, is $(\phi,Q\phi)_\mu/2$. Thus the measured loss rate plays the role of squared mass. At fixed dimension the normalization includes $-(\log\det Q)/(2N)$ in comparisons of backgrounds in common orthonormal coordinates. We take $N\to\infty$ at fixed graph before refinement.

\note{A control at zero spatial momentum.}{For trivial transport take a constant $f$ of unit mass norm. Then $L_U f=0$, and (14.1) predicts $\operatorname{Var} Y(f)=1/u$. This can also be checked directly from $\mathbb E T^2=2/u^2$. The same clock fixes the constant-mode variance and the mass term, without a fit to the return experiment.}

\pg{15}{Which return statistic measures curvature?}{Closed paths / 1205.3 and 1314.2}
On a return of duration $t$ let $H=\operatorname{Re}\tr P_{0t}/r$. Survival indicators $M_1,M_2$ are independent of the walk, with $\mathbb E M_1=s=e^{-ut}$ and $\mathbb E M_1M_2=s_2=e^{-vt}$. Compare the scores
\[
 D^{(1)}=M_1(1-H)-(1-M_1),\qquad D^{(2)}=M_1M_2-M_1 H.
\]
Set both scores to zero on nonreturn. In the first rule a live return contributes half the squared change of a uniformly selected basis tag on average, while a lost tag contributes $-1$. A dead tag still reports its position. In the second rule the reference asks for joint survival. Write $Z_0=\tr e^{-tL_0}$ for the scalar walk, $Z_U=r^{-1}\tr_{\CC} e^{-tL_U}$. By the semigroup formula, summing the expectations over starting sites gives
\[
 B^{(j)}=s(Z_0-Z_U)-\delta_j Z_0,\qquad \delta_1=1-s,\quad \delta_2=s-s_2 .
 \tag{15.1}
\]
These scores lie in $[-1,2]$. At each root take independent Poisson trials of mean $3N\zeta$ and reject with probability $(1+D^{(j)})/3$. Thinning gives the factor $e^{-N\zeta B^{(j)}}$ up to a background-independent constant at fixed graph.

\stmt{Proposition 15.1}{Dependence on the reference} Assume convergence of the forms and of the unshifted traces at fixed $t>0$ to the connection Laplacian on a smooth closed four-manifold. Compare equal volumes $V_0$. For anti-Hermitian curvature $F$, set $\mathcal Y=-\int\tr(F_{ij}F^{ij})\,\dd V$ and $\mathcal R=\int R\,\dd V$. Adding the independent open experiment and taking $t\downarrow0$ gives cost differences from
\[
 \frac12\int (|D\phi|^2+u|\phi|^2)\,\dd V+c_F\mathcal Y-c_R^{(j)}\mathcal R,\quad
 c_F=\frac{\zeta}{12r(4\pi)^2},\quad
 \frac{c_R^{(j)}}{c_F}=2r\begin{cases}u&j=1,\\ v-u&j=2.\end{cases}
 \tag{15.2}
\]
\lead{Proof} For a connection Laplacian with no potential the heat coefficients in \lit{12} give
\[
 (4\pi t)^2 Z_0=V_0+t\mathcal R/6+O(t^2),\qquad
 (4\pi t)^2(Z_0-Z_U)=t^2\mathcal Y/(12r)+O(t^3).
\]
The normalized trace cancels every pure metric term in the difference through this order. Insert $\delta_j=t\delta_j'(0)+O(t^2)$ into (15.1). Volume terms cancel between backgrounds. The surviving coefficient of $-\mathcal R$ is $\zeta\delta_j'(0)/(6(4\pi)^2)$.\qed

For first variations assume convergence also of trace derivatives as in \lit{1}, 1204.2. A uniform bound on the second parameter derivative of each normalized trace permits a difference step $t^3$. The derivative error is $O(t^3)$, as is the divided remainder from the value expansion through degree five. The comparison with spectral actions \lit{13} depends here on an independently specified return rule.

\note{An experimental control.}{At $v=u$ the two copies survive together. The second rule then loses its linear curvature term while the connection response persists. At $v=2u$ independent copies give exactly the one-copy ratio. Changing what counts as a reference return changes the inferred curvature scale.}


\pg{16}{Two coefficients of a free vacuum}{Spectral setup / 1582.1--1582.2}
Consider a distinct measurement on an ultrastatic product with a closed spin three-manifold $(\Sigma,h)$. Set $\hbar=c=1$. For each squared mass $z\ge0$ in a finite list, count real scalar components $S_z$, four-component Dirac fields $D_z$ and real Proca fields $V_z$, with $V_0=0$. Couplings are minimal. For the scalar Laplacian, squared Dirac operator and one-form Laplacian, respectively, write $P_s,P_d,P_v$. Define the common proper-time prescription
\[
 E_\epsilon(h)=-\frac12\int_\epsilon^\infty\sum_z e^{-zt}[S_z\mathcal T_t(P_s)-D_z\mathcal T_t(P_d)+V_z\mathcal T_t(P_v)]\,\frac{\dd t}{t},\quad
 \mathcal T_t(P)=\frac{\tr e^{-tP}}{\sqrt{4\pi t}}.
\]
The factor $(4\pi t)^{-1/2}$ is the heat trace per unit length of the time direction. In the Proca determinant the temporal scalar cancels the scalar subtraction \lit{14}. Use the same infrared prescription throughout for scalar zero modes.

\sub{Where the signs enter}
For $P=\nabla^*\nabla+U$, the local linear coefficient is $\tr(RI/6-U)$ \lit{12}. Ranks $1,4,3$ and endomorphisms $0,RI/4,\operatorname{Ric}$ give the following volume and curvature weights after the fermion sign,
\[
 B(t)=\sum_z(S_z-4D_z+3V_z)e^{-zt},\qquad C(t)=\sum_z(S_z+2D_z-3V_z)e^{-zt}.
 \tag{16.1}
\]
The flat energy density is $-\int_\epsilon^\infty B(t)t^{-3}\,\dd t/[2(4\pi)^2]$. Now $\mathcal R(h)$ denotes the integral on $\Sigma$. For two equal-volume spatial metrics take the same oriented difference $\Delta$ on both sides. With $K=12(4\pi)^2$,
\[
 \frac{\Delta E_\epsilon(L^2 h)}{L}=-C_R(\epsilon)\Delta\mathcal R(h)+O_h\left(\frac{1+\log(L^2/\epsilon)}{L^2}\right),\qquad
 C_R(\epsilon)=K^{-1}\int_\epsilon^\infty C(t)\frac{\dd t}{t^2}.
 \tag{16.2}
\]
Indeed at $t\le L^2$ the rescaled trace has the expansion $(4\pi t)^{-2}[L^3a_0+Lta_1+O_h(t^2/L)]$. Integration of the remainder costs $O_h(L^{-1}\log(L^2/\epsilon))$ in energy. For $t>L^2$ the spatial traces at $t/L^2$ are bounded. Their energy tail and that of the subtracted curvature term are $O_h(L^{-1})$.

We extract the large-$L$ coefficient before removing $\epsilon$, or require $\log(L^2/\epsilon)=o(L^2)$. This procedure does not control arbitrary higher-curvature terms at fixed size.

\lead{A dimensionally invariant formula} Write $C(t)=\sum_z C_z e^{-zt}$. If $C(0)=C'(0)=0$, then $C(t)/t$ vanishes at both endpoints. For an arbitrary reference squared mass $z_*>0$,
\[
 KC_R=\int_0^\infty C'(t)\frac{\dd t}{t}=\sum_{z>0} zC_z\log(z/z_*).
 \tag{16.3}
\]
Indeed subtract $e^{-z_*t}$ from every exponential in $C'$ using $\sum_z zC_z=0$, then integrate first over the mass parameter. The reference cancels. This expression will let us change the sign while keeping all ultraviolet cancellations.

\pg{17}{A sign theorem and its sharp boundary}{Spectral classification / 1583.1}
Frolov and Fursaev \lit{14}, Eqs.~(2.15)--(2.20), give the constituent sum rules. Visser \lit{15} separates finiteness conditions by curvature order. Here we ask whether finiteness alone fixes the sign once the number of mass levels is restricted. We do not impose a vanishing finite cosmological term or adjust a bare curvature term.

\stmt{Theorem 17.1}{Three-level rigidity} In the class of \S16 let $D_0=b>0$, with at most two distinct positive squared masses. A finite flat energy density and a finite $C_R=\lim_{\epsilon\downarrow0} C_R(\epsilon)$ force exactly two positive levels $u<v$. There is a positive integer $k$ such that
\[
 kv=(b+k)u,\quad C(t)=6[b-(b+k)e^{-ut}+ke^{-vt}],\qquad C_R=\frac{(b+k)u}{2(4\pi)^2}\log(v/u)>0.
 \tag{17.1}
\]
\lead{Proof} The first nonzero Taylor term of either integrand in \S16 gives a power or logarithmic divergence unless
\[
 B(0)=B'(0)=B''(0)=0,\qquad C(0)=C'(0)=0.
 \tag{17.2}
\]
These conditions also suffice, since both tails converge. The three volume equations are a Vandermonde system on at most three distinct levels. They force $S_z+3V_z=4D_z$ individually. Put $w_z=D_z-V_z$. Then $C(t)=6\sum_z w_z e^{-zt}$, $w_0=b$, and $\sum_z w_z=\sum_z zw_z=0$. One positive level cannot satisfy both equations. Solving gives $w_v=bu/(v-u)=k$ and $w_u=-b-k$.

Conversely set $D_z=V_z+w_z$, $S_z=V_z+4w_z$, with $V_z\ge\max(0,-4w_z)$ at each positive level. These are all solutions. Now $C'(t)=6(b+k)u(e^{-ut}-e^{-vt})>0$ for $t>0$. Integration by parts gives $KC_R=\int_0^\infty C'(t)\,\dd t/t$ with zero boundary terms. Writing $(e^{-ut}-e^{-vt})/t=\int_u^v e^{-zt}\,\dd z$ proves (17.1).\qed

\stmt{Counterexample 17.2}{One extra mass level} At $0,u,2u,3u$ use weights $(1,-5,7,-3)$ and the minimal counts above. Then $B\equiv0$ and both curvature moments vanish. The same integral, subtracting a common exponential because $\sum zw_z=0$, gives
\[
 2(4\pi)^2 C_R/u=14\log2-9\log3<0\qquad (2^{14}<3^9).
\]
Thus the sign can reverse even under exact flat cancellation. The three-level sign also holds with a common bounded, nonnegative weight in the curvature integral that is positive on a set of positive measure, since $C(t)>0$ for $t>0$.

\lead{Physical interpretation} For a deformation with $\Delta\mathcal R>0$ at equal volume, (16.2) predicts a decrease in the leading energy difference in the three-level model. A bare curvature term would translate this coefficient. Neither its absolute value nor its sign supplies a kinetic term for gravity.

\pg{18}{When two curvature measurements agree}{Cross-check / 1585.2}
At each positive level $u,v$ of Theorem 17.1 choose a separately addressable complex scalar multiplet of the same rank $r$ and representation, so $S_u,S_v\ge 2r$. Fix the ports before comparing the answers. Use the full representation trace in $\mathcal Y$. Let $\Delta C_F$ be the difference, in order $u$ minus $v$, of the coefficients of $+\mathcal Y$ in the energy when only the indicated port is coupled.

\lead{Gauge subtraction} For one complex multiplet the factor two for real components cancels the energy prefactor $1/2$. In the normalized four-dimensional heat trace the connection changes the term of order $t^2$ by $-\mathcal Y/12$. Since $\mathcal Y(L^2 h)=L^{-1}\mathcal Y(h)$, extract the coefficient after multiplying the energy difference by $L$. The next term is $O(L^{-2})$ after rescaling, by the next heat coefficient and exponential decay at fixed positive mass. Hence
\[
 K\Delta C_F=\int_0^\infty(e^{-ut}-e^{-vt})\,\frac{\dd t}{t}=\log(v/u).
 \tag{18.1}
\]
Each coefficient separately diverges at zero. Simultaneously charging both ports would measure a sum.

\stmt{Proposition 18.1}{Integer matching condition} Independently calibrate $u,v$ as one- and two-copy survival rates per unit squared time in \S15. Assume copy exchangeability and consistency at all copy numbers. Then $b\le k$, and
\[
 \frac{C_R}{\Delta C_F}=6(b+k)u,\qquad \frac{c_R^{(2)}}{c_F}=2ru\frac{b}{k},\qquad
 \text{agreement}\iff rb=3k(b+k).
 \tag{18.2}
\]
\lead{Proof} For $n$ copies the variance of the surviving fraction is $s(1-s)/n+(1-1/n)(s_2-s^2)$. Let $n\to\infty$ and use event containment. Then $s^2\le s_2\le s$, whence $v\le2u$. By (17.1), $(v-u)/u=b/k$. Substitute into (15.2) and (18.1).\qed

Since $r=3k(1+k/b)\ge6k$, rank six forces $b=k=1$ and $v=2u$. A minimal example with both ports is
\[
 \renewcommand{\arraystretch}{1.2}
 \begin{array}{c|rrr|rr}
 z&S_z&D_z&V_z&B_z&C_z\\\hline
 0&4&1&0&0&6\\
 u&12&18&20&0&-12\\
 2u&12&9&8&0&6
 \end{array}
 \qquad
 \begin{aligned}
 B(t)&=\sum_z B_z e^{-zt},\\
 C(t)&=\sum_z C_z e^{-zt}.
 \end{aligned}
\]
Addressing rank one instead gives $2u$ against $12u$. Matching both absolute coefficients also fixes $\zeta=r\log(v/u)$. This arithmetic tests a specified probe. It does not select a gauge group.

\pg{19}{A finite-temperature identity}{Thermal responses / 1589.1}
Keep the two ports fixed. The preparations in \hyperlink{p23}{\S23} give a common thermal weight. Poisson summation on the alternating Gaussian yields two useful expressions,
\[
 W_\beta(t)=2\sum_{j\ge1}(-1)^{j+1}e^{-j^2\beta^2/(4t)},\quad 1-W_\beta(t)=\frac{\sqrt{4\pi t}}{\beta}\sum_{n\in\ZZ}e^{-4\pi^2t(n+1/2)^2/\beta^2}.
\]
For $\beta>0$, alternation and the positive dual sum imply $0<W_\beta<1$. Insert the filter before taking the large-size limits of \S\S16 and 18. Write $R_\beta$ for the coefficient of $-\mathcal R$, $F_\beta$ for the gauge difference. Thus
\[
 KR_\beta=\int_0^\infty W_\beta(t)C(t)\frac{\dd t}{t^2},\qquad KF_\beta=\int_0^\infty W_\beta(t)(e^{-ut}-e^{-vt})\frac{\dd t}{t}.
 \tag{19.1}
\]
At $t=0$ the Gaussian suppresses both integrands. At infinity the first decays at least as $t^{-2}$ and the second exponentially. In particular $F_\beta>0$.

\stmt{Theorem 19.1}{Interval ratio} In the class of Theorem 17.1, for any $0<\beta_1<\beta_2$ and $\beta>0$,
\[
 \boxed{\frac{\beta_2^2 R_{\beta_2}-\beta_1^2 R_{\beta_1}}{2\int_{\beta_1}^{\beta_2}\beta F_\beta\,\dd\beta}
 =6(b+k)u=\frac{C_R}{\Delta C_F}<\frac{R_\beta}{F_\beta}.}
 \tag{19.2}
\]
\lead{Proof} Since $W_\beta$ depends on $t/\beta^2$, $t\,\partial_t W_\beta=-(\beta/2)\partial_\beta W_\beta$. Integrate $\partial_t(W_\beta C/t)$ on the half-line. Both endpoint terms vanish. The two Gaussian formulas dominate the derivatives at the respective ends uniformly on compact positive $\beta$ intervals. Equation (17.1) gives
\[
 K(R_\beta+\tfrac12\beta R'_\beta)=\int_0^\infty W_\beta(t)C'(t)\frac{\dd t}{t}=6(b+k)u\,K F_\beta .
 \tag{19.3}
\]
Multiply by $2\beta$ and integrate to obtain the equality. To check the sign put $x=t/\beta^2$. For $x\le1/4$, the derivative of the first series in $x$ has alternating terms with strictly decreasing magnitudes proportional to $j^2 e^{-j^2/(4x)}$. For $x\ge1/4$, every term in the dual sum including its prefactor decreases with $x$. Hence $\partial_\beta W_\beta<0$. Since $C(t)>0$, $R'_\beta<0$, proving the strict inequality.\qed

Neither infinite temperature nor differentiation of noisy data is required by (19.2). The denominator still requires measurements inside the interval.

\lead{High-temperature check against the vacuum coefficients} The discarded weight satisfies $\int_0^\infty(1-W_\beta(t))\,\dd t=\beta^2\int_0^\infty(1-W_1(y))\,\dd y$. The last integral is finite by the dual series. Since $C(t)/t^2$ and $(e^{-ut}-e^{-vt})/t$ are bounded, $R_\beta=C_R+O(\beta^2)$ and $F_\beta=\Delta C_F+O(\beta^2)$ as $\beta\downarrow0$. The ratio at a single temperature therefore tends to the interval value from above.

\pg{20}{What a temperature window identifies}{Inverse problem / 1589.1--2}
Thermal inversion occurs, for example, in the recovery of vibrational spectra from specific heat \lit{16}. Here one measures two responses and recovers a signed combination of particle counts. We give a local-in-temperature form of the converse in \lit{1}, 1589.1.

\stmt{Theorem 20.1}{Uniqueness on an open window} Allow any finite list of squared masses in (16.1), with $C(0)=C'(0)=0$. Keep $0<u<v$ fixed in (19.1). The interval quotient in (19.2) equals $A$ on every subinterval of some nonempty open window in $(0,\infty)$ if and only if
\[
 C(t)=A\left(\frac{1-e^{-ut}}{u}-\frac{1-e^{-vt}}{v}\right).
 \tag{20.1}
\]
\lead{Proof} Differentiate in the upper endpoint. The integration by parts leading to (19.3) gives, throughout the window,
\[
 H(\beta)=\int_0^\infty W_\beta(t) E(t)\frac{\dd t}{t}=0,\quad
 E(t)=C'(t)-A(e^{-ut}-e^{-vt})=\sum_{z>0}e_z e^{-zt}.
\]
The exponents are distinct after grouping. For complex $\beta$ in $|\arg\beta|<\pi/4$, on every compact subset there is $c>0$ with $\operatorname{Re}\beta^2>c$. The Gaussian series is bounded in absolute sum by $O(e^{-c/(4t)})$ near zero and $O(\sqrt t)$ at infinity, the latter by integral comparison. Since $E$ decays exponentially, the integral is holomorphic there. The identity theorem extends the zero to every $\beta>0$.

For $s>0$ take the Mellin transform in $\beta$, using $\beta=y\sqrt t$. This gives
\[
 0=\left(\int_0^\infty y^{s-1}W_y(1)\,\dd y\right)\Gamma(s/2)\sum_z e_z z^{-s/2}.
\]
The first factor is finite and positive. Replacing $e_z$ by $|e_z|$ gives a finite majorant for the double integral. Multiply the last sum by the smallest $z$ to the power $s/2$, send $s$ to infinity and repeat to remove all coefficients. Thus $E=0$. Integrating with $C(0)=0$ proves (20.1). The reverse follows from (19.3) with $C'=A(e^{-ut}-e^{-vt})$.\qed

\lead{The ambiguity} If $B_z=0$ at each level, then at an extra positive mass $C_z=B_z=0$ implies $S_z=D_z=V_z$. These triples are invisible to both weights. Exact functions on an interval are much stronger data than any finite list of ratios. Analytic continuation supplies no stability guarantee for noisy observations.

\lead{An alternative with a pole bound} If at most $N$ distinct positive exponents occur including $u,v$, a residual $R_\beta+\beta R'_\beta/2-AF_\beta=o(\beta^{2(N-1)})$ at $\beta\downarrow0$ also suffices. Subtract the zero limit and multiply by $K$. This gives $-\int_0^\infty(1-W_1(y))E(\beta^2 y)\,\dd y/y$. Now $E(0)=0$. For $1\le j<N$ the Taylor coefficient at $\beta^{2j}$ is a nonzero multiple of $E^{(j)}(0)$ since the corresponding moments are positive and finite. The next moment bounds the remainder. The resulting $N$ zero moments determine the finite weights by Vandermonde inversion.

\pg{21}{A reproducible test with three mass levels}{Worked example / $b=k=u=1$}
Use the rank-six table in \S18. Express squared masses and response ratios in units of $u$. Then $C=6(1-e^{-t})^2$. The individual ratios at $\beta=1$ and $2$ are $13.8808$ and $20.1012$. Equation (19.2) predicts exactly $12$ on every positive interval.

\begin{center}
\definecolor{intervalcolor}{HTML}{964925}
\begin{tikzpicture}[x=3.14cm,y=.062cm,font=\sffamily\fontsize{9}{11}\selectfont,text=mut]
 \foreach \ry in {0,20,40,60}{
   \draw[hr,very thin] (.5,\ry) -- (4,\ry);
   \node[left] at (.5,\ry) {\ry};
 }
 \foreach \rx in {0.5,1,1.5,2,2.5,3,3.5,4}
   \node[below] at (\rx,0) {\rx};
 \draw[sea,line width=1.45pt] plot[smooth] coordinates {
     (0.5,12.463293) (0.625,12.725788) (0.75,13.048584) (0.875,13.433012)
     (1,13.880758) (1.125,14.393918) (1.25,14.975040) (1.375,15.627177)
     (1.5,16.353928) (1.625,17.159493) (1.75,18.048722) (1.875,19.027172)
     (2,20.101160) (2.125,21.277834) (2.25,22.565239) (2.375,23.972399)
     (2.5,25.509404) (2.625,27.187510) (2.75,29.019248) (2.875,31.018550)
     (3,33.200884) (3.125,35.583414) (3.25,38.185170) (3.375,41.027242)
     (3.5,44.132994) (3.625,47.528309) (3.75,51.241852) (3.875,55.305375)
     (4,59.754043)
 };
 \draw[intervalcolor,line width=1pt,dashed] (.5,12) -- (4,12);
 \node[anchor=west,text=sea] at (.55,48) {Single-temperature ratio $R_\beta/F_\beta$};
 \draw[sea,->] (2.52,46) -- (3,34);
 \fill[sea] (1,13.880758) circle (1.75pt);
 \fill[sea] (2,20.101160) circle (1.75pt);
 \node[fill=white,text=intervalcolor,inner sep=2pt] at (3.18,12) {Interval value $=12$};
 \node at (2.25,-17) {Inverse temperature $\beta$ in units of $1/\sqrt{u}$};
\end{tikzpicture}
\end{center}
{\small\color{mut}\textbf{Figure 1.} Calculated gauge and curvature responses. The dashed line represents the value for all intervals, while the continuous curve uses one temperature at a time.}

\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}rrrr@{}}
\toprule
$[\beta_1,\beta_2]$ & $K[\beta^2 R_\beta]_{\beta_1}^{\beta_2}$ & $2K\int_{\beta_1}^{\beta_2}\beta F_\beta\,\dd\beta$ & Quotient\\
\midrule
$[0.5,1]$ & 5.19851429 & 0.43320952 & 12.0000\\
$[1,2]$ & 13.11778424 & 1.09314869 & 12.0000\\
$[2,3]$ & 9.70214260 & 0.80851188 & 12.0000\\
$[3,4]$ & 5.22430119 & 0.43535843 & 12.0000\\
\bottomrule
\end{tabular}
\end{center}

\lead{Reproduction} For $z>0$ integrate each Gaussian against $e^{-zt}\dd t/t$ and $e^{-zt}\dd t/t^2$. The integral representation of the modified Bessel function gives
\[
 I_z=4\sum_{j\ge1}(-1)^{j+1}K_0(j\beta\sqrt z),\quad J_z=\frac{8\sqrt z}{\beta}\sum_{j\ge1}\frac{(-1)^{j+1}}{j}K_1(j\beta\sqrt z).
\]
For $z=0$ the second integral gives $J_0=8\sum_{j\ge1}(-1)^{j+1}/(j\beta)^2=2\pi^2/(3\beta^2)$. Compute $KF_\beta=I_1-I_2$ and $KR_\beta=6(J_0-2J_1+J_2)$. The thermal spectral methods have precedents in \lit{30}, \lit{31}. The check here uses different integrals for the numerator and denominator.

For $z=1,2$ and $\beta\ge0.5$, truncating after 180 terms leaves each alternating tail bounded by the next term, below $3\cdot 10^{-40}$. Adaptive quadrature of $2K\beta F_\beta$ used absolute and relative tolerances $10^{-12}$. The largest absolute residual before rounding was below $10^{-12}$. This is a numerical consistency check, with no observed particle data.


\pg{22}{One generator with different preparations}{Local realization / 1590.1}
A comparison of ratios could accidentally compare incompatible apparatus. We specify what can be shared. At fixed mesh and periodic volume, let $\eta$ encode local metric and link labels. Use common canonical field coordinates and the time-independent Hamiltonian
\[
 \mathbb H=D\otimes I+\sum_\eta|\eta\rangle\langle\eta|\otimes H_\eta,\qquad
 H_\eta=H_{B,\eta}+\dd\Gamma(h_{F,\eta})+V_0(\eta)I.\tag{22.1}
\]
Here $D$ is a symmetric graph Laplacian for single-label transitions, $H_B$ is a positive quadratic oscillator Hamiltonian and $h_F$ is the one-body fermion matrix. Each term uses bounded neighbourhoods. A conserved binary variable for each transition multiplies its Laplacian by the projection onto the enabled setting. Disabling the transitions pins the labels without changing the matter coefficients.

\lead{Spatial input} Use the multiplicities of \S18 and the local discretization of \lit{1}, 1581.1. We assume its smooth-background convergence and eigenvalue bounds for weak, smooth, diagonal periodic deformations. For a flat massless two-component block at spacing $a$, the squared frequency at dimensionless momentum $\theta$ is
\[
 a^{-2}\big[\sin^2\theta_1+\sin^2\theta_2+(\sin\theta_3+2-\cos\theta_1-\cos\theta_2)^2\big].
\]
The only zeros are $0$ and $(0,0,\pi)$ modulo periods. Their derivatives in the unsquared symbol have opposite orientations and unit speeds. Both cones count toward one Dirac field. A positive Wilson mass lifts the other corners in each massive block. Operational access to mixed occupations and to the transfers in \S9 is a separate hypothesis.

\stmt{Proposition 22.1}{A common mass calibration} In periodic rest blocks select one occupation and set $m=\sqrt u$. Use $mZ_1X_2$ and $m(X_1+Z_1X_2)$, with Pauli matrices on two binary factors. Their squares are $uI$ and $2uI$ by anticommutation. Each has zero computational diagonal. Thus the probabilities for an unchanged word in time $\tau$ are $\cos^2(m\tau)$ and $\cos^2(\sqrt2m\tau)$. Requiring no change at each of $\lfloor t/\tau^2\rfloor$ steps yields $e^{-ut}$ and $e^{-2ut}$ in the limit, respectively. Use independent copies of the first contact in the joint trial of \S15. Their product survival is $e^{-2ut}$, which the second rest contact checks separately.\qed

The charged scalar oscillator with $\Omega^2=L_U+u$ has Euclidean covariance $e^{-|s|\Omega}/(2\Omega)$ at separation $s$. Fourier transformation in $s$ gives $(p_0^2+L_U+u)^{-1}$, the resolvent in (14.1) on the spatial product with a time direction. Remove the mass shift before applying survival to a return trace. Shared masses, rest preparation and the clock are inputs. The elapsed monitoring time grows as $t/\tau$, so this construction does not give a fixed-duration apparatus.

\lead{Order of limits} At fixed volume and mesh, truncate oscillators in Hermite bases. Finite Hermite sums form a common core of the quadratic operators. The compressions extended by zero converge on the core. Uniform resolvent bounds then give strong resolvent convergence and convergence of waits on bounded time intervals. Remove this truncation before sending the monitoring time to infinity.

\pg{23}{How to read a thermal response in real time}{Released labels / 1587--1590}
Enable the transitions in (22.1). Prepare $(|\eta\rangle+|\eta'\rangle)/\sqrt2$ and a field state $\rho$. Measure the initial acceleration $a_\rho$ of a diagonal label observable $O$. In $-[\mathbb H,[\mathbb H,O]]$ the purely label term is independent of $\rho$. Taking the two off-diagonal matrix entries in the superposition gives
\[
 a_\rho-a_\sigma=D_{\eta\eta'}(O_{\eta'}-O_\eta)\tr[(\rho-\sigma)(H_{\eta'}-H_\eta)].\tag{23.1}
\]

\stmt{Proposition 23.1}{Three preparations} At $\eta$ prepare the following field states at the indicated inverse temperatures. Infinity means the ground state.
\begin{center}
\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrrr@{}}
\toprule
State & Oscillators & Fermions & Coefficient $c_j$\\
\midrule
$\rho_0$ & $\infty$ & $\infty$ & $1$\\
$\rho_1$ & $\beta$ & $\beta$ & $1$\\
$\rho_2$ & $2\beta$ & $\beta$ & $-2$\\
\bottomrule
\end{tabular}
\end{center}
Work on segments with no zero fermion energy. Assume a refinement with connected label pairs separated by a step $s$ in a smooth direction. For each such pair, divide $\sum_j c_j a_{\rho_j}$ by $sD_{\eta\eta'}(O_{\eta'}-O_\eta)\ne0$. The limit is the directional derivative of
\[
 \mathcal E_\beta=\sum_B f_\beta(\omega)-\sum_F f_\beta(|\lambda|),\qquad
 f_\beta(w)=-\beta^{-1}\log(1+e^{-\beta w}),
\]
where $\omega>0$ are oscillator frequencies and $\lambda$ are signed one-body energies.

\lead{Proof} The coefficients sum to zero. Taylor expansion in (23.1) leaves the weighted mean of $\partial H_\eta$. Differentiation of the thermal partition function by trace cyclicity gives weights $1/2+n_B(\beta\omega)$ on frequency derivatives, $n_B(x)=(e^x-1)^{-1}$. The halves cancel and $n_B(x)-2n_B(2x)=1/(e^x+1)$. For fermions the remaining occupation is $\mathbf{1}_{\lambda<0}-(1+e^{\beta\lambda})^{-1}=-\operatorname{sgn}(\lambda)f_\beta'(|\lambda|)$. Join isolated crossings by continuity of the integrated observable. Keep a common infrared lift on scalar zero modes.\qed

Expanding the logarithm and using
\[
 e^{-aw}=\frac{a}{2\sqrt\pi}\int_0^\infty t^{-3/2}e^{-a^2/(4t)-w^2t}\,\dd t
\]
with $a=j\beta$ gives exactly the weight of \S19 in the trace of \S16. The factor $j\beta$ cancels $1/(j\beta)$ from the logarithm. Absolute summation after integration holds at positive frequencies. At isolated zeros use the continuous value of $f_\beta$. Take the mesh limit at fixed size and $\beta$, then dilate. A change of $D_{\eta\eta'}$ cancels from the calibrated acceleration while changing the transition probability from $\eta$ to $\eta'$ at time $\tau$ by its leading factor $|D_{\eta\eta'}|^2\tau^2$. Thus the response cannot fix the evolution of geometry.


\pg{24}{Which observers can test a vacuum equation?}{Curvature measurements / 132.5}
Consider a connected region of a smooth Lorentzian four-manifold of signature $(-,+,+,+)$. Assume the geometry is given. We ask what spatial curvature readings imply. Compare clock measurements \lit{17} and the distinct local horizon argument \lit{18}.

Fix a registered orthonormal frame $(e_0,e_1,e_2,e_3)$. For a unit timelike $u$, let $s(u)$ sum the spacetime sectional curvatures of the three coordinate planes of any orthonormal triad in $u^\perp$. Contraction gives $s(u)=G(u,u)$ for the Einstein tensor $G=\operatorname{Ric}-\tfrac12\mathrm{Scal}\,g$. Using intrinsic slice curvatures alone would miss the extrinsic terms of the Gauss equation.

\stmt{Proposition 24.1}{Ten direct curvature tests} Fix $0<b<1$ and a constant $a$. Measure at $e_0$ and at $u(n)=(e_0+bn)/\sqrt{1-b^2}$ for
\[
 n=\pm e_i\quad(1\le i\le3),\qquad n=(e_i+e_j)/\sqrt2\quad(i<j).
\]
If each reading differs from $3a$ by at most $\delta$, then the frame components of $\operatorname{Ric}-3ag$ are bounded by $C_b\delta$.

\lead{Proof} Put $T=G+3ag$. The rest reading bounds $T_{00}$. The other residuals give
\[
 (1-b^2)(s(u(n))-3a)=T_{00}+2bT_{0n}+b^2T_{nn}.\tag{24.1}
\]
Differences and sums on opposite axes determine $T_{0i}$ and $T_{ii}$. Each bisector then gives $T_{ij}$ by subtracting $(T_{ii}+T_{jj})/2$ from $T_{nn}$. All inversions are bounded at fixed $b$. Trace reversal gives the assertion.\qed

\lead{Measurement error} Assume the calibrated reconstruction of \lit{1}, 132.1, with mesh $h$ and frame error in curvature $O(\ell^2+h^2/\ell^2+h/\ell)$ at separation $\ell$. Taking $\ell=h^{1/3}$ adds $O_b(h^{2/3})$ to the bound. Locally uniform vanishing residuals on increasingly dense centres therefore imply $\operatorname{Ric}=3ag$ by continuity.

\lead{Beyond the linear case} For a fixed rotation-invariant analytic function of the spatial and mixed curvature blocks, zero with nonzero differential at constant curvature $a$, \lit{1}, 129.1--129.3, supplies a separate local estimate. Near that reference, twenty generic normals bound the trace-free Ricci norm by a constant times the largest absolute residual. Zeros then imply $\operatorname{Ric}=\Lambda g$ with constant $\Lambda$ by Bianchi. For a purely spatial law, 129.6 also fixes $\Lambda=3a$. The linear proof above uses no small-curvature assumption.

\lead{An alternative in 132.5} For a different set of ten normals, \lit{1}, 132.2--132.4, gives a rank-14 second moment for the spatial and mixed curvature blocks after spatial rotations and subtraction of the rest rotation average, if both Weyl and trace-free Ricci curvature occur. Their convex hull contains zero by averaging, hence a 14-dimensional simplex. A common $m_h$-bit decoder with worst error $\delta_h$ for all means of $N_h$ entries, allowing repetitions and no side information, would cover that simplex by $2^{m_h}$ balls of radius $O(\rho_h)$, $\rho_h=\delta_h+h^{2/3}+1/N_h$, by rounding mixture weights. A Weyl witness and $2^{m_h}\rho_h^{14}\to0$ would thus force the trace-free Ricci tensor to vanish.

\pg{25}{Why the matter energy becomes quadratic}{Canonical geometry / 366.1}
On a spatial slice write $w=\sqrt{\det g}$, $t=\pi/w$ for metric momentum per volume. For scalar fields $\phi$ and a compact gauge group let $P,E_i$ be scalar and gauge momenta per volume, $Z_i=D_i\phi$, and $B_i$ the magnetic field in an orthonormal frame. Take the normal generator $\int Nw(K-aR)$, $a>0$, with smooth invariant $K(g,t,\phi,P,Z,E,B)$ and no other derivatives.

\lead{Input from the bracket} Require the bracket of two normal generators with lapses $N,L$ to generate gauge-covariant spatial displacement $g^{-1}(N\dd L-L\dd N)$ off shell. The derivative comparison in \lit{1}, 366.1, reduces $K$, up to momentum translation generated by $\int wu(\phi)$, to $(t:t-(\tr t)^2/2)/a+F(\phi,P,Z,E,B)$ in that frame. For each cyclic $i,j,k$,
\[
 F_x\cdot F_y=x\cdot y,\qquad x=(P,E_j,E_k),\quad y=(Z_i,B_k,-B_j).\tag{25.1}
\]

\stmt{Proposition 25.1}{Rigidity after the bracket reduction} If $F$ is jointly convex on the entire matter space at fixed $\phi,g$, then (25.1) forces $F$ to be quadratic plus a constant.

\lead{Proof} Freeze variables outside a pair $Y=(x,y)$. Write $p=\nabla_Y F$, $H=F''_{YY}$, and let $J$ swap the lists. Differentiation gives $HJp=JY$. Thus along $Y'=Jp$ one has $p'=JY$. The resulting flow $Y_s=cY+dJp$ exists for all $s$, with $c=\cosh s$, $d=\sinh s$. Its invertible derivative satisfies
\[
 H_s(cI+dJH)=cH+dJ,\qquad H_s=H(Y_s).
\]
If $Hz=0$, then $H_sz=\tanh(s)Jz$. Positivity for both signs forces $z^{\mathsf T} Jz=0$, then $H_sz=0$ and $z=0$. Thus $H>0$. Since $JH$ is similar to $H^{1/2}JH^{1/2}$, it is real diagonalizable. Both $cI+dJH$ and $cJH+dI$ are invertible for every $s$. Since $\tanh s$ ranges over $(-1,1)$, each eigenvalue of $JH$ has modulus one. Hence $HJH=J$, so $p=HY$. Along rays $p(rY)/r$ is constant and tends to $H(0)Y$.

Each coordinate belongs to a pair. Interpolating in each at $-1,0,1$ gives a polynomial. Convexity bounds it below by its value at zero and above by the average of its values on the rescaled coordinate axes. These grow at most quadratically.\qed

\lead{Freedom left} Rotation and coefficient comparison in 366.1 give
\[
 2(F-V)=P^{\mathsf T} G^{-1}P+\sum_i\big[Z_i^{\mathsf T} GZ_i+(E_i-\Theta B_i)^{\mathsf T} M^{-1}(E_i-\Theta B_i)+B_i^{\mathsf T} MB_i\big].
\]
Indeed rotation leaves $F_P=G^{-1}P$, so $P$ terms in (25.1) fix $F_{Z_i}=GZ_i$. For the Hessian $Q$ on $(E_i,B_i)$, (25.1) gives $Q\Omega Q=\Omega$ with standard symplectic matrix $\Omega$. Completing the square gives symmetric $\Theta$ and $M>0$. The matrices, including $G>0$, can vary equivariantly with $\phi$ and $V$ is invariant. Compare \lit{20}, \lit{21}.

\lead{Why global convexity matters} In one pair $F=\sqrt{(1+x^2)(1+y^2)}-1$ solves $F_xF_y=xy$ and is convex in each argument separately. Yet its Hessian determinant changes sign at $|xy|=1$. The identity alone allows nonlinear energy laws.

\pg{26}{From a weak bracket to relativistic streams}{Canonical geometry / AQ.1.1}
Keep the spatial metric and its conjugate momentum density $\pi$. Each of finitely many streams has canonical phase $\theta_i$ and density $r_i$. Write $w=\sqrt{\det g}$, $P=\pi/w$, $n_i=r_i/w>0$ and $p_i=\dd\theta_i$. The constraints are
\[
 F(P,n,p)-DR(g)=0,\qquad -2\nabla_jP^j{}_k+\sum_i n_i p_{ik}=0.
\]
Here $D>0$ is constant and $F$ a $C^3$ spatial scalar on the full indicated domain.

\lead{Input from the geometric constraint} Require the Poisson bracket of two integrals of $w(F-DR)$ against arbitrary compactly supported lapses to vanish on every local solution. Assume $F_P(0,n_*,0)=0$ off shell at one positive $n_*$ and positive shear inertia. The planar solution and separation results of \lit{1}, AQ.3--4, then give, for one $a>0$,
\[
 F=\frac aD\big(P:P-\tfrac12(\tr P)^2\big)+f(n,p),\qquad
 \sum_i f_{n_i} f_{p_i}=a\sum_i n_i p_i.\tag{26.1}
\]
This reduction uses independent density derivatives and transverse momentum variations on solutions. One preferred slicing would be insufficient.

\stmt{Proposition 26.1}{Independent reversals} In (26.1) assume $f$ is even in each $p_i$, $f_{n_i}>0$ and $f(n,0)=\sum_i m_i n_i$ for every positive population, $m_i>0$. Then
\[
 f(n,p)=\sum_i n_i\sqrt{m_i^2+a|p_i|_g^2}.\tag{26.2}
\]

\lead{Proof} Taking the odd part in $p_i$ leaves $f_{n_i} f_{p_i}=an_i p_i$. Hence dependence on this momentum is radial. Turn on one momentum at a time. With $u=|p_i|_g^2/2$, $n=n_i$ and $q=f_n$, obtain
\[
 f_u=an/q,\qquad q_u+(an/q^2)q_n=a/q.
\]
When activating stream $i$, its term at rest is still $m_i n_i$ by induction, so $q(n,0)=m_i$. The characteristics $q^2=m_i^2+2au$, $n=n_0q/m_i$ cover all $n>0$ without crossing. Integrating $f_u$ adds $n(q-m_i)$, proving (26.2).\qed

Divide the normal constraint, $D$ and all masses by $\sqrt a$ to express the common speed as one. To check closure, let $b=N\dd L-L\dd N$. Antisymmetrizing the two lapse variations before rescaling leaves
\[
 \int w\left[D(F_P^{ij}-g^{ij}\tr F_P)\nabla_i b_j+\sum_k f_{n_k}f_{p_k}\cdot b\right].
\]
The first tensor is $2aP$. Integrating once and using (26.1) gives $a$ times the spatial constraint smeared with $b^\sharp$, even off shell. The price of the weaker bracket test is a fixed curvature term and restricted matter. Compare \lit{19}, \lit{22}. Nothing here equates the rescaled $D$ to $C_R$ in \hyperlink{p17}{Section 17}.

\pg{27}{Why the ordered response has infinite rank}{Ordered measurements / 1509.1}
Consider three meters with temporal profiles $\epsilon^{-1}h((t-t_*)/\epsilon)$. Take smooth nonnegative unit-mass shapes supported successively in $(-3,-2)$, $(-1,0)$ and $(0,1)$. The first probes the inverse metric trace with a spatial mask equal to one on a laboratory ball. Its momentum is $P=\lambda p$ with expansion parameter $\lambda$. The next two read a clock field with masks $M,N$. Write $D,B(M),A(N)$ for the centred translations in time order, $[A,B]_\hbar=[A,B]/(\mathrm{i}\hbar)$, and $[x^n]$ for coefficient extraction.

\lead{Physical input} In \lit{1}, 1453.1, 1481.1, 1495.1, 1498.1 and 1509.1, the highest drive power exhausts all free field factors at tree order. At zero later momenta this yields
\[
 [\lambda^{n+2}p^n][A(N),B(M)]_\hbar=I\iint N(x)k_n(x-y)M(y)\,\dd^3x\,\dd^3y.\tag{27.1}
\]
Use the following inputs from that calculation. Inside a ball of radius $R$, $k_n$ is smooth, radial and supported in $|x-y|\le R/4$. Its integral is analytic in the width on a common small interval and equals
\[
 -\epsilon c[P^n](aP^2+bP+d)^{-1/2}+O_n(\epsilon^2),\qquad c,a,d>0,\quad b^2>4ad.
\]
Here the homogeneous spatial metric is $QI_3$ with trace momentum $\nu$ conjugate to $Q$. An impulse generated by $3P/Q$ shifts $\nu$ by $3P/Q^2$. The squared clock energy then has the form $a_0(\nu+3P/Q^2)^2-d_0$, $a_0,d_0>0$, positive at $P=0$. This explains the two-root condition. Compare the perturbative framework of \lit{23}.

\stmt{Proposition 27.1}{Separated masks} Outside a countable set of small widths, every $n\ge0$ in (27.1) has infinite bilinear rank across opposite open half-balls.

\lead{Proof} Both roots have the same sign. Write $aP^2+bP+d=d(1-P/r_1)(1-P/r_2)$. At order $n$, the binomial expansion of its inverse square root sums positive multiples of $r_1^{-j}r_2^{j-n}$ for $0\le j\le n$. These all have the same sign. The countably many analytic moments have at most countably many zeros in total.

At any remaining width let $r>0$ be the outer support radius of $k_n$. For arbitrary $m$ take $0<mh<r/8$ and $r-h<z<r$ with $k_n(ze_1)\ne0$. For $i,j=1,\ldots,m$ set $x_i=(z/2+ih)e_1$, $y_j=(-z/2+jh)e_1$. Then $k_n(x_i-y_j)$ is triangular with nonzero diagonal. Narrow unit-mass smooth masks around these points preserve nonsingularity.\qed

\lead{A signal on the first meter} The ordered evolution in 1509.1 gives $\partial_p[A,B]_\hbar=\lambda^{-1}[[A,B]_\hbar,D]_\hbar$. Taking the coefficient at $p=0$ yields $[\lambda^4][[A(N),B(M)]_\hbar,D]_\hbar=K_1(N,M)I$, with $K_1$ the integral in (27.1) for $n=1$. Thus the response acts nontrivially even on a fixed observable.

Local bilinear terms vanish across disjoint supports. A sum of $l$ products of linear mask functionals has rank at most $l$. For the theory of finite-rank convolution see \lit{24}. The exclusion is order by order inside causal reach, without assuming series convergence.


\pg{28}{One coupling for the vacuum and its response}{Two-layer fermions / BI.2}
Could one interacting vacuum give both a prescribed particle spectrum and stable shear waves? We study a concrete mirror-fermion model in the setting of symmetric mass generation \lit{25}. It is independent of the free-field multiplicities in \S18. Links equal the identity and no Gauss constraint is imposed. Conclusions need rechecking for dynamical gauge fields, such as those in \lit{26}.

\lead{Model} Take an even cubic torus of side $L\ge4$, $V=L^3$, unit spacing and antiperiodic fermions. Thus $p_j=(2n_j+1)\pi/L$ modulo $2\pi$. Use the full Fock space, spin Pauli matrices $A=(\sigma_x,\sigma_z,\sigma_y)$ and layer matrices $\tau$ with $\tau_z=+1$ on $a$, $-1$ on $b$. The lift $\dd\Gamma$ sums the one-body operator over occupied factors. For $m>0$ put
\[
 H_m=\dd\Gamma\big(\tau_z A\cdot\sin p+\tau_xw_p\big)+mD,\quad
 w_p=\sum_j(1-\cos p_j),\quad D=\sum_x(I-|s_x\rangle\langle s_x|)_b.\tag{28.1}
\]
Both layers have five types $(Q,u,d,\ell,e)$ with multiplicities $(6,3,3,2,1)$ before spin. Total charge $\mathcal Q$ counts occupations with weights $(1,-4,2,-3,6)$ and no shift.

The prescribed even neutral site state is $4s=|0\rangle+v_1+\sqrt2v_2+2v_3+\sqrt8v_4$. To reproduce BG.6 of \lit{1}, normalize these four creation tensors in order, acting on the empty site,
\[
 \begin{aligned}
 &\epsilon_{ij}(Q^{ai}Q^{bj})(u_a d_b),\qquad \epsilon_{ij}(Q^{ai}u_a)(\ell^j e),\\
 &\epsilon_{abc}\epsilon_{ij}\epsilon_{kl}(Q^{ai}Q^{bj})(Q^{ck}\ell^l),\qquad \bigwedge^4\ell\,\bigwedge^2 e.
 \end{aligned}
\]
Parentheses contract spin by the alternating form. The repeated color and doublet indices range over three and two values. The squared norms before normalization are $48,24,288,1$. The last tensor fills both types in lexicographic order. Distinct type counts ensure orthogonality.

\lead{Crossing hypothesis} Write $F_L,G_L$ for the minima on $\mathcal Q\ge1,\mathcal Q\le0$. On one compact interval $I\subset(0,\infty)$ assume $F_L-G_L$ starts negative and later becomes nonnegative for every large even $L$. Write $a_L$ for its first zero and fix $M_\star=\liminf_{L\ \mathrm{even}\to\infty}a_L$. If every ground vector at $M_\star$ is neutral in every large box, then $F_L(M_\star)>G_L(M_\star)$, giving $a_L<M_\star$ and thus $a_L\to M_\star$.

\lead{Independent spectral requirement} The target is the free particle and hole list of fifteen two-component species at unit speed, measured above a neutral zero-momentum ground line. BI.2.2 of \lit{1} gives a useful separate criterion. Delete only mixing of $a$ orbitals at $|p|\le L^{-3/4}$ and factor off these free orbitals, keeping all $b$ modes. For the remaining Hamiltonian, let $\Delta_L$ be the gap between its lowest two levels counted with multiplicity. Agreement of all charge and momentum counts at fixed cutoffs for $L$ times excitation energy away from limiting levels requires $L\Delta_L\to\infty$ and ultimately a neutral residual ground line of momentum zero. Below we need only first-shell consequences of the target.

\pg{29}{A long-wave shear lowers the ground energy}{Static response / BI.3.1}
For a site strain $uf$ use the frame $e=I+uf$ or $\exp(uf)$. In (28.1) replace $\sin p_i$ by $\sum_j\{e_{ij},\sin p_j\}/2$ and each $1-\cos p_j$ by $\{e_{jj},1-\cos p_j\}/2$, with braces denoting anticommutators. Take $f(x)=\sqrt2\operatorname{Re}(Se^{\mathrm{i}q\cdot x})$ for small nonzero $q\in(2\pi/L)\ZZ^3$, $S$ symmetric traceless and $\tr S^\dagger S=2$. Then $\sum_x\tr f(x)^2=2V$.

Let $T,B$ be the first two Hamiltonian derivatives at $u=0$, $E(u)$ the minimum, $G=H_m-E(0)$, $R$ its inverse off the ground space, zero on it. Brackets average over that space. As in stress response \lit{27}, set $b=\langle B\rangle/V$, $X=2\langle TRT\rangle/V$.

\stmt{Theorem 29.1}{Uniform loss} For all sufficiently large $L$ and small $|q|>0$ there is a common $c_*>0$ independent of $m>0$ such that
\[
 \limsup_{u\to0}\frac{E(u)+E(-u)-2E(0)}{Vu^2}\le b-X\le
 \begin{cases}
 -c_* & \text{affine,}\\
 -20\sqrt3/\pi-c_* & \text{exponential.}
 \end{cases}\tag{29.1}
\]

\lead{Proof} Average normalized trials proportional to $\Omega-uRT\Omega$ over a ground basis. The odd terms cancel in the symmetric difference. The affine law gives $b=0$. For exponential frames the second variation inserts $f^2$. Cubic symmetry makes the mean frame derivative isotropic, so translation gives $b=2\langle H_m-mD\rangle/(3V)$. The $a$ sea times the site states gives an upper bound $-15\sum_p|\sin p|$ on the kinetic expectation, since $D\ge0$ and the $b$-layer hopping averages to zero in the product trial. Use $|\sin p|\ge\sum_j|\sin p_j|/\sqrt3$ and mean $|\sin p_j|=2/(L\sin(\pi/L))\ge2/\pi$.

Some coordinate axis or bisector $n$ has $|(I-nn^{\mathsf T})Sn|\ge1/2$ for the following reason. If the squared off-diagonal norm is at least one, test columns. Otherwise use $\sum_{i<j}|S_{ii}-S_{jj}|^2=3\sum_i|S_{ii}|^2$ and opposite bisectors. In the spin basis along $n$, the mean squared modulus of the two off-diagonal entries of $A\cdot Sn$ equals that squared transverse norm. Choose the sign of $n$ giving the larger entry.

In a small cube about $\kappa n$, $|q|\ll\kappa\ll1$, pair negative $a$ lines at $p$ with positive lines at $p+q$. The $a$-layer stress block $A\cdot S(\sin p+\sin(p+q))/(2\sqrt2)$ gives magnitude $\ge\kappa/4$ by continuity for a sufficiently small fixed relative cube size. With $a_{p,\pm}$ annihilating the two sign modes on $a$ and $b_{p,\pm}$ the corresponding spin modes on $b$, the ground equations imply
\[
 (G+|\sin p|)a_{p,+}\Omega=-w_pb_{p,+}\Omega,\qquad
 (G+|\sin p|)a_{p,-}^\dagger\Omega=w_pb_{p,-}^\dagger\Omega.
\]
Unwanted components have norm at most $w_p/|\sin p|=O(\kappa)$. Thus each selected column of the one-body density is within $O(\kappa)$ of the ideal filled or empty column.

Rotate the $N\gtrsim V\kappa^3$ pairs by a skew generator $J$ with aligned phases. Each ideal commutator contributes at least $\kappa/2$ with error $O(\kappa^2)$ since the stress columns have norm $O(\kappa)$. Hence $|\langle[T,J]\rangle|\gtrsim N\kappa$. Half the mean double commutator gives $\langle J^\dagger GJ\rangle\lesssim N\kappa$ since $[D,J]=0$ and each kinetic column costs $O(\kappa)$. Ground trace kills internal commutators. Weighted Cauchy--Schwarz yields $2VX\langle J^\dagger GJ\rangle\ge|\langle[T,J]\rangle|^2$. Fix $\kappa$ to get $X\gtrsim\kappa^4$.\qed

\pg{30}{Can the same local correction fit every box?}{Joint response / BK.8.1}
A gradient term $D_0x$ vanishes for long waves, where $d_j=e^{\mathrm{i}q_j}-1$ and $x=|d|^2$. It cannot offset (29.1). Keep the flat Hamiltonian at $M_\star$ and its first derivative $T$. Allow a new direct second derivative from one Hermitian symbol of range two in lattice units. We isolate the fit in BK.8.1 of \lit{1}, using the actual vacuum responses. The spectral condition in \S28 and bounded inertia must also be checked at that same coupling.

\lead{Inputs} Test every nonzero grid momentum and every polarization from \S29 satisfying $Sd=0$, real at $q=-q$ modulo $2\pi$ where $f(x')=Se^{\mathrm{i}q\cdot x'}$. Assume a simple ground state and uniformly bounded $X$ and $I_T=2\langle TR^3T\rangle/V$. Fix $D_0,A_0>0$. Take a real basis $B_1,\ldots,B_n$ of allowed symbols with real spatial kernels, including $x^2I$. At a reading $a=(L,q,S)$ and proposed squared speed $v>0$ set
\[
 \beta_i(a)=\frac{\tr[S^\dagger(B_i(q)S)]}{2x},\qquad y(a)=X/x-D_0+v(A_0+I_T).
\]
A single coefficient vector $c$ gives limiting squared speed $v$ on both polarizations precisely when $\beta\cdot c-y\to0$ uniformly on $\mathcal A_j=\{L\ge j,\ 0<|q|\le1/j\}$. Indeed the static form divided by $x$ is $D_0+\beta\cdot c-X/x$, and $A_0+I_T$ is bounded above and away from zero.

\stmt{Proposition 30.1}{Eliminating the coefficients} Such a $c$ exists exactly when
\[
 \delta_j=\sup\left|\sum_a\alpha_a y(a)\right|\to0,\qquad
 \sum_a|\alpha_a|\le1,\quad \sum_a\alpha_a\beta(a)=0,\tag{30.1}
\]
over signed lists of at most $n+1$ readings from $\mathcal A_j$, including different sizes.

\lead{Proof} Any fit bounds $\delta_j$ by its worst error. On finite sets the reverse follows by separating the data from the column space in the uniform norm \lit{28}. An extremal annihilator has support $\le n+1$, since on a larger support one can perturb both ways preserving the $n$ constraints and the $\ell^1$ norm within the same orthant. A basis of rows bounds fits in their span. Compactness thus gives a fit $c_j$ with error $\delta_j+1/j$ on each late tail.

For $\rho(z)=\lim_j\sup_{\mathcal A_j}|\beta\cdot z|$, differences $c_i-c_j$ have finite $\rho$ bounded by the sum of their errors. Modulo $\ker\rho$, the space with finite $\rho$ is finite dimensional. Lift the limit of $c_j-c_{j_0}$ and add back $c_{j_0}$. The triangle inequality gives zero limiting error. Adding a large multiple of $x^2I$ ensures static positivity away from zero without changing the limit.\qed

\lead{Frequency and falsification} For gaps $\Delta>0$ with spectral projections $P_\Delta$, let $\mu_\Delta=2\langle TP_\Delta T\rangle/(V\Delta)$. The change from the static stiffness at Euclidean frequency $\nu$ is
\[
 A_0\nu^2+\sum_\Delta\mu_\Delta\,\nu^2/(\Delta^2+\nu^2)\ \in\ [A_0\nu^2,(A_0+I_T)\nu^2].
\]
Thus static control suffices for this quadratic test. Two boxes at identical $q,S$ cancel every coefficient by subtraction. A nonvanishing difference of $y$ along such a long-wave sequence excludes the proposed speed, even if each box admits its own fit. Existence of a passing fit at $M_\star$ is open.

\pg{31}{A one-sided test on a doubling sequence}{Finite-size comparison / BL.2.1}
Measure gaps in units of $L^{-1}$. With the boundary signs of \S28 each free particle or hole has limiting scaled energy $|\xi|$ for $\xi\in\pi(2\ZZ+1)^3$. The lowest value $e_\star=\sqrt3\pi$ occurs for either sign of charge. Thus a necessary condition at $M_\star$ is
\[
 f_L(M_\star)\to e_\star,\qquad f_L(m)=L(F_L(m)-G_L(m)).
\]
Finite-size methods often estimate a scaling exponent \lit{29}. The next test uses only a uniform one-sided loss of running maxima. Repeated crossings are allowed.

On the interval $I$ of \S28 take $p_L(m)=\max_{t\in I,\ t\le m}f_L(t)$. The sector minima are continuous since they are lowest eigenvalues of finite matrices. For $0<u<v<e_\star$ write $[z]_+=\max(0,z)$ and set
\[
 h_L(m)=\min(v,\max(u,p_L(m))),\qquad d_L=\max_{m\in I}[h_L(m)-h_{2L}(m)]_+.
\]
\stmt{Theorem 31.1}{Exclusion by a single chain} For any even $L_0$ put $L_i=2^iL_0$. Then
\[
 \sum_{i\ge0}d_{L_i}<\infty\quad\Longrightarrow\quad\limsup_{i\to\infty}p_{L_i}(M_\star)\le u.
 \tag{31.1}
\]
Consequently summability on even one such chain excludes the target.

\lead{Proof} If the upper limit exceeds $u$, take $t$ strictly between $u$ and the lesser of $v$ and that upper limit. Choose $i$ so late that $p_{L_i}(M_\star)>t$ and $\sum_{r\ge i}d_{L_r}<t-u$. Since $f_{L_i}$ starts negative, its first hit of $t$ occurs at some $m<M_\star$. Keep $m$ fixed. For $k>i$,
\[
 h_{L_k}(m)\ge t-\sum_{r=i}^{k-1}d_{L_r}>u.
\]
Hence $a_{L_k}\le m$, contradicting the liminf defining $M_\star$ over all even sizes. Finally $f_L\le p_L$.\qed

\lead{Why clipping matters} For $t\in[u,v]$ let $c_L(t)$ denote the first hit if present. Over attained levels put $D_L=\sup_t[t-p_{2L}(c_L(t))]_+$, $j_L=[u-p_{2L}(c_L(u))]_+$, both zero if none occur. Then $\max(d_L,j_L)\le D_L\le d_L+j_L$. Indeed at any positive clipped loss move back to the first hit of the smaller box's clipped value. The larger maximum can only decrease. Conversely its shortfall below $u$ at a hit is at most $j_L$. The entrance term is therefore unnecessary for (31.1). Summability for (28.1) is open.

\note{A test of the distinction.}{On $[-1,1]$ set $f_L(m)=u-2uL[-1/L-m]_++2v[m]_+$. These model curves increase to $u$ at $-1/L$, stay there until zero and then rise with a common slope. The clipped curves agree, yet $f_{2L}(-1/L)=-u$. Thus $d_L=0$ and $j_L=2u$. This is an example about the two statistics, independent of the lattice model.}

\pg{32}{An extra charged level at a moving coupling}{Charged spectrum / BL.4.1}
Now separate $\mathcal Q=0$ from $\mathcal Q\ne0$, including both signs. Write $E,J$ for the unrestricted and charged minima of $H_m$. On the shell $S=\{(\pm\pi/L,\pm\pi/L,\pm\pi/L)\}$, the target has $8(15+15)=240$ charged particles and holes counted with multiplicity. The next one-body shell and the cheapest two-body states cost $\sqrt{11}\pi$ and $2\sqrt3\pi$ in scaled units. Both exceed $2\pi$.

\stmt{Theorem 32.1}{A consequence of matching the first shell} Assume that at $M_\star$ for every large even $L$ the ground state is neutral and exactly $240$ charged levels lie below $E+2\pi/L$. Also assume $L(J-E)\to e_\star$. Then at some $m_L^\circ\in(a_L,M_\star)$ all ground vectors are neutral and at least $241$ charged levels lie within $O(L^{-2})$ of $E(m_L^\circ)+r_0$, where $r_0=\sqrt3\sin(\pi/L)$.

\lead{Proof} Delete mixing only for the $a$ orbitals in $S$. Subtract the common energy of their filled negative sea, neutral since the type charges sum to zero with multiplicity. Write
\[
 H_m=r_0 N_S+K_m+U_S,\qquad \|U_S\|\le240\cdot3(1-\cos(\pi/L))=:\epsilon_L.
\]
$N_S$ counts shell deviations. $K_m$ retains every $b$ orbital. Each deleted hop, including its adjoint, has norm at most $w_p$. Let $e_0,e_c$ be the neutral and charged minima of $K_m$, $g=e_c-e_0$. Without mixing the unrestricted and charged minima are $\min(e_0,e_c)$ and $\min(e_0+r_0,e_c)$. Min--max gives
\[
 \big|J-E-\min(r_0,[g]_+)\big|\le2\epsilon_L.
 \tag{32.1}
\]
A charged ground vector at $a_L$ forces $g(a_L)<r_0$. At $M_\star$, (32.1) forces $g>0$. If $g\le r_0$, combine the $240$ single deviations with one neutral residual minimizer. Also take a charged residual minimizer with the shell sea. All $241$ orthogonal charged trials lie within $r_0$ of the deleted minimum. Min--max then gives at least $241$ charged levels below $E+2\pi/L$, since $L(r_0+2\epsilon_L)\to e_\star<2\pi$. This contradicts the count.

Thus $g(M_\star)>r_0$. Continuity gives a crossing $g=r_0$ in $(a_L,M_\star)$. There the $241$ orthogonal trials all minimize the deleted charged sector. Min--max puts the first $241$ charged levels within $2\epsilon_L$ of $E+r_0$, so $J>E$ for large $L$.\qed

\lead{An observable distinction} At $m_L^\circ$ project the trial space onto the true charged spectral window $E+r_0\pm L^{-3/2}$. Every unit trial vector $\psi$ satisfies
\[
 \|(H_{m_L^\circ}-E-r_0)\psi\|\le2\epsilon_L.
\]
By the spectral theorem the squared norm lost is at most $4L^3\epsilon_L^2=O(L^{-1})$. Thus the projected Gram matrix is $I+O(L^{-1})$ in operator norm. Its inverse square root orthonormalizes the projected trials, changing each by $O(L^{-1})$. Within that window one can therefore prepare a vector with no shell deviation and $240$ with one deviation, each assignment with probability $1-O(L^{-1})$. They need not be individual eigenvectors. The extra level concerns a volume-dependent coupling. It supplies no extra particle at $M_\star$.


\pg{33}{Independent tests and unresolved questions}{Discussion}
The examples separate agreement of measurements from identification of a physical dynamics. Three comparisons would use information withheld from the fit.

\lead{A transfer away from the test rays} Calibrate $b,Q$ from the front function and fix $m_0$ by spectroscopy. At a new transfer $k$, Theorem 9.1 predicts
\[
 [\nu(k)-b\cdot k]^2-k^{\mathsf T}Qk=4m_0^2,\qquad \nu(k)-b\cdot k\ge0.
\]
A reproducible lower channel falsifies the proposed edge. An apparent higher threshold also calls for a check of missing spectral weight. Exact validity of the large-transfer premises cannot be established by a finite scan.

\lead{A temperature interval excluded from calibration} Fix the masses, multiplicities, representation and survival rates first. Put $A=6(b+k)u$ with $k$ now the integer of \S17. Test
\[
 \mathcal D=[\beta^2R_\beta]_{\beta_1}^{\beta_2}-2A\int_{\beta_1}^{\beta_2}\beta F_\beta\,\dd\beta=0.
 \tag{33.1}
\]
For exact $A$ and temperature calibration, uniform absolute errors $\epsilon_R,\epsilon_F$ and quadrature error $\epsilon_I$ in the integral give
\[
 |\widehat{\mathcal D}-\mathcal D|\le(\beta_1^2+\beta_2^2)\epsilon_R+|A|(\beta_2^2-\beta_1^2)\epsilon_F+2|A|\epsilon_I.
\]
This additive test avoids division by a small gauge difference. Uncertain masses, temperature and finite-size effects require further error terms.

\lead{A second box} At fixed $M_\star$ and identical $q,S$ in boxes $L,2L$, a fixed correction in \S30 cancels. For squared speed $v$ the difference
\[
 (X_{2L}-X_L)/x+v(I_{T,2L}-I_{T,L})
\]
must vanish in the nonzero long-wave limit. A failure excludes that speed. A pass leaves comparisons across directions and the absolute spectrum unresolved.

\sub{Three missing steps}
One microscopic system must still realize the required preparations and measurements with the same clocks. Its evolution must also determine a geometric kinetic term and source law. Equation (23.1) shows why matching static coefficients cannot do this alone. Finally, an independent observational test needs a specified instrument and uncertainties for a quantity unused in fitting the theory. These are distinct open problems. The results above leave physical unification undecided.

\note{A discriminating next measurement.}{Prepare a localized geometric label and measure its short-time transition probability before fitting any thermal response. That measurement fixes $|D_{\eta\eta'}|$ for a selected edge of (22.1). Keep it fixed when predicting the unnormalized acceleration difference in (23.1). This comparison probes information lost when the rate is divided out.}


\pg{34}{Sources and related work, 1--15}{References / I}
\begingroup\small\raggedright
\refitem{1}{Y. Li, \emph{Relational Dynamics and the Emergence of Physical Structure}, w001 (2026). \website. \href{https://github.com/liyc-math/liyc-math.github.io/releases/tag/rd-r000001-5cfaabd247b1}{Edition record}. Statement identifiers in this paper refer to the w001 research manuscript, second proof-review revision. They are independent of the pagination of the individual volumes.}
\refitem{2}{S. Singh, M. James and M. Rudary, \emph{Predictive State Representations: A New Theory for Modeling Dynamical Systems}, UAI (2004). \arx{1207.4167}.}
\refitem{3}{G. Chiribella, G. M. D'Ariano and P. Perinotti, \emph{Informational derivation of quantum theory} (2011). \arx{1011.6451}, especially Theorem 20.}
\refitem{4}{L. Masanes, M. P. M\"uller, D. P\'erez-Garc\'ia and R. Augusiak, \emph{Entanglement and the three-dimensionality of the Bloch ball} (2011). \arx{1111.4060}.}
\refitem{5}{G. de la Torre, L. Masanes, A. J. Short and M. P. M\"uller, \emph{Deriving quantum theory from its local structure and reversibility} (2011). \arx{1110.5482}.}
\refitem{6}{Y. Li, \emph{Quantum Reconstruction from a Clock, a Swap and a Replay Test} (2026). \hx{2612.05335v1}. \zen{25472774}. Framework in \S1.1. Theorem 2, p. 3, proved in \S\S3--4, pp. 7--13. See Proposition 7 for density and Lemma 8 for exact control.}
\refitem{7}{Y. Li, \emph{Quantum Reconstruction from One Elementary Interaction} (2026). \hx{2612.05345v1}. \zen{25473599}. Assumptions and Theorem 1, pp. 2--4. Proposition 9, p. 9, gives the normalization of the source second moment.}
\refitem{8}{M. Oszmaniec and Z. Zimbor\'as, \emph{Universal extensions of restricted classes of quantum operations} (2017). \arx{1705.11188}.}
\refitem{9}{G. Pint\'er, G. Frank, D. Varjas and A. P\'alyi, \emph{The geometry of the Hermitian matrix space and the Schrieffer--Wolff transformation} (2024). \arx{2407.10478}.}
\refitem{10}{J. Bros and H. Epstein, \emph{Microcausality and energy-positivity in all frames imply Lorentz invariance of dispersion laws} (2002). \arx{hep-th/0204118}.}
\refitem{11}{G. M. D'Ariano and P. Perinotti, \emph{Derivation of the Dirac equation from principles of information processing} (2013). \arx{1306.1934}.}
\refitem{12}{D. V. Vassilevich, \emph{Heat kernel expansion: user's manual} (2003). \arx{hep-th/0306138}, Eqs. (4.26)--(4.28).}
\refitem{13}{A. H. Chamseddine and A. Connes, \emph{The spectral action principle} (1996). \arx{hep-th/9606001}.}
\refitem{14}{V. Frolov and D. Fursaev, \emph{Black hole entropy in induced gravity: Reduction to 2D quantum field theory on the horizon} (1998). \arx{hep-th/9806078}, \S2.}
\refitem{15}{M. Visser, \emph{Sakharov's induced gravity: A modern perspective} (2002). \arx{gr-qc/0204062}.}
\endgroup

\pg{35}{Sources and related work, 16--31}{References / II}
\begingroup\small\raggedright
\refitem{16}{G. Weiss, \emph{On the inversion of the specific-heat function}, Prog. Theor. Phys. \textbf{22}, 526--530 (1959). \href{https://doi.org/10.1143/PTP.22.526}{doi:10.1143/PTP.22.526}.}
\refitem{17}{Y. N. Obukhov and D. Puetzfeld, \emph{Measuring the gravitational field in General Relativity: From deviation equations and the gravitational compass to relativistic clock gradiometry} (2018). \arx{1811.10474}.}
\refitem{18}{T. Jacobson, \emph{Thermodynamics of spacetime: The Einstein equation of state} (1995). \arx{gr-qc/9504004}.}
\refitem{19}{S. A. Hojman, K. Kucha\v{r} and C. Teitelboim, \emph{Geometrodynamics regained}, Ann. Phys. \textbf{96}, 88--135 (1976). \href{https://doi.org/10.1016/0003-4916(76)90112-3}{doi:10.1016/0003-4916(76)90112-3}.}
\refitem{20}{E. Anderson and J. Barbour, \emph{Interacting vector fields in Relativity without Relativity} (2002). \arx{gr-qc/0201092}.}
\refitem{21}{S. Deser and O. Sar\i o\u{g}lu, \emph{Hamiltonian electric/magnetic duality and Lorentz invariance} (1997). \arx{hep-th/9712067}.}
\refitem{22}{H. Gomes and V. Shyam, \emph{Extending the rigidity of general relativity} (2016). \arx{1608.08236}.}
\refitem{23}{M. D\"utsch and K. Fredenhagen, \emph{Algebraic quantum field theory, perturbation theory, and the loop expansion}, Commun. Math. Phys. \textbf{219}, 5--30 (2001). \href{https://doi.org/10.1007/PL00005563}{doi:10.1007/PL00005563}.}
\refitem{24}{F. Andersson and M. Carlsson, \emph{On general domain truncated correlation and convolution operators with finite rank}, Integral Equations Operator Theory \textbf{82}, 339--370 (2015). \href{https://doi.org/10.1007/s00020-015-2217-6}{doi:10.1007/s00020-015-2217-6}.}
\refitem{25}{J. Wang and Y.-Z. You, \emph{Symmetric mass generation} (2022). \arx{2204.14271}.}
\refitem{26}{N. Craig, \emph{Hamiltonian formulation of chiral lattice gauge theories} (2026). \arx{2612.33953v1}.}
\refitem{27}{B. Bradlyn, M. Goldstein and N. Read, \emph{Kubo formulas for viscosity: Hall viscosity, Ward identities, and the relation with conductivity} (2012). \arx{1207.7021}.}
\refitem{28}{T. J. Rivlin and H. S. Shapiro, \emph{A unified approach to certain problems of approximation and minimization}, J. Soc. Indust. Appl. Math. \textbf{9}, 670--699 (1961). \href{https://doi.org/10.1137/0109056}{doi:10.1137/0109056}.}
\refitem{29}{M. P. Nightingale, \emph{Scaling theory and finite systems}, Physica A \textbf{83}, 561--572 (1976). \href{https://doi.org/10.1016/0378-4371(75)90021-7}{doi:10.1016/0378-4371(75)90021-7}.}
\refitem{30}{A. H. Chamseddine, A. Connes and W. D. van Suijlekom, \emph{Entropy and the spectral action} (2018). \arx{1809.02944}.}
\refitem{31}{R. Dong, M. Khalkhali and W. D. van Suijlekom, \emph{Second quantization and the spectral action} (2019, revised 2020). \arx{1903.09624v2}.}
\endgroup

\end{document}